\pdfmapfile{+cm.map}
\pdfmapfile{+cmextra.map}
\pdfmapfile{+symbols.map}
\documentclass[11pt]{article}
\usepackage[margin=28mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,enumitem,booktabs}\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\U}{\mathcal U}
\newcommand{\Prj}{\operatorname{Proj}}
\newcommand{\tw}{\operatorname{tw}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\ind}{\mathbf 1}
\DeclareMathOperator{\Proj}{Proj}

\newcommand{\C}{\mathbb C}
\title{Universal and Local C*-Algebras of Quantum Events: An Equational and Classification Survey}
\author{Joaquim Reizi Higuchi\\ \small The Open University of Japan, School of Graduate Studies,\\ \small Natural and Environmental Sciences, Chiba, Japan\\ \small ORCID: 0009-0006-1392-3770}
\date{25 December 2026 (expanded survey version 0.6.3)}
\begin{document}\sloppy\maketitle
\begin{abstract}
Projection presentations encode quantum-event order together with associative multiplication, norm, and matrix positivity. We survey universal, amalgamated and tracial C*-algebra models, tracing the development of residual finite dimensionality, matrix approximation, synchronous game algebras, and the effective norm problem. For finite-dimensional trees of unital algebras, compatible faithful vertex traces characterize residual finite dimensionality and give an explicit matrix norming bound for each vertex polynomial. We distinguish this from cyclic gluing: exact relative-unitary separator elimination handles treewidth two, and a fixed-rank Boolean theta diagram shows that individually feasible cycles do not guarantee joint representations at any common integral scale. We give a detailed account of quotient-diagonal boundary profiles, central bidual supports and an exact ideal-theoretic obstruction to detecting forced orders from ordinary boundary projections. Finally, a uniform-angle infinite-dimensional diagram separates finite scalar moment matching from exact finite joint lattice realization. Established results, unpublished supporting proofs and residual questions are identified separately. The focus is on precise representation, classification and decidability boundaries, not a claim that general weak or strong Hilbert embedding has been solved.
\end{abstract}
\noindent\textbf{Keywords:} C*-algebras; amalgamated free products; residual finite dimensionality; projection order; quantum logic.\\
\textbf{MSC 2020:} 46L05, 46L09; 03B60, 06C15.
\tableofcontents
\section{Introduction}
The theory of quantum propositions has two distinct but closely connected mathematical sources: the lattice of closed subspaces of a Hilbert space and the algebra of operators representing observations. The former emphasizes logical order, orthocomplementation and exact intersections; the latter permits numerical transition probabilities, multiplication of noncommuting events and operator norms. Projection presentations sit at their interface. The work of Harding--Wang \cite{HW} provides the larger quantum-logical setting and the set of open questions that motivates this survey.

A recurring theme is that an exact Hilbert representation, a finite-dimensional norm witness, and an approximation by finite matrix moments cannot be substituted for one another. We develop the foundations of this distinction before turning to the central structural problem: how can local operator representations be glued while preserving the information that is relevant to quantum events? A tree of finite-dimensional C*-algebras presents a tractable exact norming problem, controlled by positive integral multiplicities. Graphs with cycles require coherent relative unitaries. Infinite-dimensional shared boundary algebras introduce an additional issue: a forced order can be mediated by a central support projection of the bidual even when every ordinary boundary projection comparison is blind to it.

The survey is organized around these progressively finer data types. The first part provides definitions, historic developments and representative examples; the next part treats full amalgamation and the effective norming theorem, then exact transport on graphs and the order-mediation problem. The final part relates uniform projection-angle constraints to finite noncommutative moment data, develops states, probabilities, measurements, composition and quantum information independently, and formulates precise outstanding problems. Some results are elementary explanatory proofs of known mechanisms, while the recent separator, profile and fixed-gap results are documented in contemporaneous unpublished supporting proofs \cite{frt012,frt015,frt021}; they are not represented as established journal literature or as worldwide priority claims. Their scope is stated explicitly. In particular nothing below proves a general decision procedure for all finite projection presentations or settles the full Hilbert embedding problem.

\paragraph{Reading guide.}
A reader entering from ordered algebra may first read Sections 2--3 for the distinction between projection order and associative products, then Sections 4--6 for the translation among operator, order, and probabilistic models. A reader interested in finite representations can proceed directly to the approximation taxonomy in Section 7, the compatibility criterion in Section 9, and its exact norm algorithm in Section 11. The later sections concern specified boundary data and must not be treated as theorems for every operator algebra. To make the change of language visible at each step, the following comparison separates the ambient model, a retained invariant, and the hypothesis needed to pass to the next model.

\begin{center}\small
\begin{tabular}{p{.23\linewidth}p{.27\linewidth}p{.38\linewidth}}
\toprule
Ambient model & Retained data & What is needed to transfer a result\\
\midrule
Commutative C*-algebra & spectrum, positive functions & all products commute; duality reverses arrows\\
C*-algebra & operator norm, products, positive cone & complete positivity and exact relations are distinct\\
Von Neumann algebra & also normal suprema, supports & normality of embeddings; faithful compatible states\\
Jordan model & symmetric product and order & extra orientation to reconstruct associative product\\
Operator system & matrix order & multiplicative-domain hypotheses for homomorphisms\\
Projection diagram & selected order and sums & exact represented meets, joins and nonorders cannot be presumed\\
\bottomrule
\end{tabular}
\end{center}

The proof-dependency diagram below distinguishes three established mechanisms from the additional obligations introduced by the marked diagram. Arrows indicate the route of reasoning, not unconditional inclusions between classes of algebras.
\[
\begin{array}{c@{\quad}c}
\text{faithful vertex traces} & \text{all-order positive moments}\\
\downarrow\text{ (integer multiplicities)} & \downarrow\text{ (GNS)}\\
\text{exact matrix norms on trees} & \text{bounded operator model}\\
\downarrow\text{ (fixed algebraic data)} & \downarrow\text{ (additional gap localizers)}\\
\text{semialgebraic decision} & \text{exact prescribed lattice diagram}\\[5pt]
\multicolumn{2}{c}{\text{cyclic transport and internal separators require independent hypotheses}}
\end{array}
\]
The last statement is the central distinction motivating the open questions.

\paragraph{Common survey framework.}
For comparison with surveys of other quantum-algebra models, the following index identifies all fifteen structural questions and the sections in which they are treated. The five additional quantum-theoretic subjects are then developed independently in Sections 16--20. A negative entry (such as the failure of arbitrary C*-projections to form a lattice) is a structural boundary, not a missing axiom silently imposed on the model.

\begin{center}\small
\begin{tabular}{p{.31\linewidth}p{.60\linewidth}}
\toprule
Common topic & Scope and section\\
\midrule
1. Axiomatic foundations & C*-identity, involution and completeness (2)\\
2. Typical models & Hilbert representations, matrices, commutative algebras (3--5)\\
3. Subobjects & Norm closure, hereditary algebras, corners (4.1, 5.1)\\
4. Congruences and quotients & Closed two-sided ideals, faithful representations (3.1, 4.1, 14)\\
5. Free generation & Universal bounded presentations, free amalgams (3.1, 5.3, 9)\\
6. Products & Direct, tensor, reduced, and graph products (4--5, 19)\\
7. Decomposition & Matrix blocks, generic position, order-zero components (3--4)\\
8. Equational theory & Exact word equalities, metric language, projection constraints (2, 4.5, 11)\\
9. Classification & K-theory, Cuntz semigroup, multiplicity and trace data (4--5)\\
10. Finiteness and completeness & RFD, matrix approximation, biduals, exact finite witnesses (7, 10--11, 15)\\
11. Decision theory & Computable norms, consistency, fixed-model decision (4.5, 11)\\
12. Duality and categorical structure & Gelfand, Bratteli, enveloping covers (4.1, 5)\\
13. Relations with other algebras & Lattices, Jordan and operator systems (3, 5--6, 10)\\
14. Unsolved questions & Precise residual obligations (21)\\
15. Quantum applications & States, probabilities, instruments, composites, information (16--20)\\
\bottomrule
\end{tabular}
\end{center}

\section{Objects and languages}
A unital complex C*-algebra is a complete normed involutive algebra with $\|a^*a\|=\|a\|^2$. We use either the unital complex *-algebra signature or the many-sorted metric language with bounded balls; these are not interchangeable. For a projection $p=p^*=p^2$, $p\le q$ means $qp=p$. A finite PVM is a finite orthogonal family of projections summing to $1$. In infinite dimension the meet in a von Neumann projection lattice may not belong to a C*-subalgebra. Therefore the projection set of an arbitrary C*-algebra is not automatically an OML. Even inclusion of order events does not determine multiplication or joint spectral values.

A finite presentation by bounded *-generators and *-polynomial relations has a universal C*-completion when its representations yield a finite universal norm. For projection generators the norm is at most one; the finite presentation may nevertheless have only trivial representations. The algebraic relations $p_i^2=p_i=p_i^*$ yield a word problem modulo exact identities. In the analytic completion the relevant equality is vanishing of the universal seminorm, which need not share an algorithm with the algebraic quotient. A unital algebra is residually finite dimensional (RFD) if its finite-dimensional *-representations separate all elements; this is stronger than approximation by almost-representations and different from finite embeddability of finite OML fragments. For fixed matrix dimension and rational relations and polynomial nonzero thresholds, feasibility is a real semialgebraic problem; the unbounded-dimension decision problem does not follow from this observation.
\section{Representations and the origin of projection presentations}
The projection-based formulation of quantum logic does not make operator multiplication redundant. For example, a two-dimensional Hilbert lattice has height two; all distinct rays have the same meet and join, so the abstract order records very little of their relative position. The associated rank-one projections retain the transition probabilities. In a C*-algebra the natural observable associated with a yes--no event is a projection, and the probability of the event in a state $\phi$ is $\phi(p)$. There is no reason, without further hypotheses, for a state to be multiplicative on noncommuting events. The distinction is already visible before asking any question about finite-dimensional approximation.

Throughout we use unital complex C*-algebras and unit-preserving *-homomorphisms unless otherwise specified. With zero algebras allowed as universal presentations, a zero universal algebra has no representation on a nonzero Hilbert space. For a concrete algebra the unit is required to be the ambient identity. A faithful *-homomorphism is injective; faithfulness of a vector state is a different requirement. We also distinguish faithfully representing a vertex from faithfully representing an entire universal product.

\subsection{States, the GNS construction and universal norms}
A positive normalized functional $\phi$ defines a semi-inner product on $A$ by
\[
 (a,b)_\phi=\phi(a^*b).
\]
The null space is invariant under left multiplication: for $s\in A$, positivity of $\|s\|^2 1-s^*s$ implies
$\phi(a^*s^*sa)\le\|s\|^2\phi(a^*a)$. Quotient and completion therefore produce a representation $\pi_\phi$ with distinguished cyclic vector $[1]$. Conversely every unit vector in a unital representation determines a state in this way. For $a\ne0$, there is a state taking a positive value on $a^*a$: on the commutative algebra generated by $a^*a$ and $1$ evaluate at its maximum spectral value, and extend the state to the full algebra using Hahn--Banach and positivity. The direct sum of such cyclic representations is faithful. These are standard constructions used here as tools for gluing, not new representation theorems.

For a finite collection of contraction generators, start with the free complex unital *-algebra $F$ in the designated symbols and their adjoints, and factor by the two-sided *-ideal $I$ of polynomial relations. Taking the supremum of operator norms over all representations sending the generators to contractions yields a finite C*-seminorm: each evaluated monomial has norm at most the product of its coefficient norm and the generator bounds. Its zero space may be larger than the algebraically generated ideal. Quotienting by the zero space and completing gives the universal C*-algebra. The separation of individual words in the algebraic quotient, in this completion, and in its finite matrix representations are three different tasks. If the generators are projections, boundedness follows directly from the exact equations $x^*=x=x^2$.

It is useful to formulate this distinction by introducing ideals in the free bounded-generator C*-algebra $F_b$:
\[
 J_\infty=\bigcap_{\pi\in\mathrm{Rep}(\mathcal R)}\ker\pi,
 \qquad
 J_{\mathrm{fd}}=\bigcap_{\pi\in\mathrm{Rep}_{\mathrm{fd}}(\mathcal R)}\ker\pi.
\]
Here every $\pi$ satisfies the prescribed relations $\mathcal R$; an empty intersection is the full algebra. Then $J_\infty\subseteq J_{\mathrm{fd}}$. Residual finite-dimensionality of the universal presented algebra $F_b/J_\infty$ is exactly equality of the two ideals. RFD means that for each nonzero element \emph{some} finite-dimensional representation detects it. It does not assert injectivity of any one finite representation, preservation of every order relation in a fixed finite vector model, or a uniform test dimension for all nonzero elements. Zero detection for a prescribed presentation and membership in one of these closed ideals can have different effective complexities.

\subsection{Projection order, compatibility and meet}
For two orthogonal projections in $B(H)$, $p\le q$ is equivalent to $qp=p$, which by adjoints is equivalent to $pq=p$. This follows from containment of the range of $p$ in that of $q$. The range of $pq$ need not be a closed subspace or equal the intersection; in general $pq$ is not self-adjoint. If the projections commute, however, $pq$ is a projection and is the meet. The join is $p+q-pq$; in the orthogonal case it is simply $p+q$. These formulas explain why every orthogonal sum relation can be expressed by quadratic polynomial constraints but arbitrary meet preservation cannot be inferred from that observation alone.

In a von Neumann algebra the meet can instead be obtained as the strong operator limit of $(pqp)^n$ as $n\to\infty$: the positive contraction $pqp$ has its eigenspace at eigenvalue one precisely on $pH\cap qH$, and its other spectral values are in $[0,1)$. Spectral calculus and dominated convergence give the strong limit. Norm convergence requires the absence of spectrum approaching one from below on the orthogonal complement of the eigenspace at one. Thus the same formal sequence determines a complete-lattice meet in a von Neumann algebra and may fail to have a norm limit in the C*-algebra generated by $p,q$. For instance a pair of graph subspaces with slopes tending to zero produces principal angles tending to zero. A uniform Friedrichs gap gives the additional norm control, whereas mere finite orthosum consistency gives none. Section~\ref{sec:gaps} examines the consequences for finite exact realizations.

\subsection{Two projections: canonical generic position and the spectral parameter}
An elementary block calculation provides a concrete model for the distinction between order and multiplication. Suppose $K$ is a Hilbert space, $0\le C\le 1$ is a positive contraction, $S=(1-C^2)^{1/2}$, and regard the following as projections on $K\oplus K$:
\[
 p=\begin{pmatrix}1&0\\0&0\end{pmatrix},\qquad
 q=\begin{pmatrix}C^2&CS\\CS&S^2\end{pmatrix}.
\]
The second matrix is $VV^*$ for the isometry $Vx=(Cx,Sx)$. If neither $C$ nor $S$ has a kernel, all four intersections of signed ranges of $p,q$ are zero. The abstract sub-ortholattice generated by these two projections then has the same six elements as a pair of distinct nonorthogonal lines, independently of the spectrum of $C$. Yet $pqp$ on the first coordinate is $C^2$; its spectral values determine transition data and the norm of $pq$. Thus the associative C*-structure distinguishes examples that the marked ortholattice cannot. This construction is the generic block in Halmos's description of two subspaces \cite{halmos}. The four signed-coordinate intersections form reducing summands; the other two-coordinate block accounts for the continuous spectral part. The generic position assumption is essential when inferring the stated lattice form.

For a real scalar $0<c<1$, the above $2\times 2$ matrices generate $M_2(\C)$ because $p$ and $p q(1-p)$ give a nonzero off-diagonal matrix unit; but changing $c$ changes $\|pqp\|$. A marked unitary equivalence between two such pairs would preserve the trace of $pq$ and hence $c^2$. Even two binary contexts therefore carry continuous representation parameters after their order relations have stabilized. Ortholattice equations, norm identities, and classification up to marked unitary conjugacy should be separated at this first example.

\subsection{Finite-dimensional algebras, traces and integer restriction profiles}
For a finite-dimensional unital C*-algebra $A=\bigoplus_{j=1}^s M_{d_j}(\C)$ a trace state is
\[
 \tau(a)=\sum_{j=1}^s w_j\operatorname{tr}_{d_j}(a_j),
 \quad w_j\ge0,\qquad\sum_jw_j=1.
\]
Faithfulness is precisely $w_j>0$ for all $j$. A representation into $M_N$ is classified up to unitary conjugacy by integers $m_j\ge0$ with $N=\sum_j d_jm_j$; the normalized trace has weights $w_j=d_jm_j/N$. Exact matrix realization of a specified trace therefore requires rationality of its normalized minimal-projection weights $w_j/d_j$. A faithful representation in a finite factor with arbitrary trace weights need not satisfy this arithmetic restriction.

For an embedding $D=\bigoplus_iM_{c_i}\to A$ the restriction of the $j$th simple representation of $A$ has multiplicities $r_{ji}$ with $d_j=\sum_i c_ir_{ji}$. A vector $m=(m_j)$ restricts to $r^Tm$. If two such algebras have embeddings of the same $D$, their representations are equivalent on $D$ precisely when these restricted multiplicity vectors coincide. This formulation remains valid for arbitrary finite trees; integer equations describe \emph{the same} fixed multiplicity data at every incidence.

For the incompatible matrix example of Brown--Dykema \cite[Example 2.4]{bd}, take $A=M_2$, $B=M_3$, and $D=\C^2$ whose first minimal projection maps to ranks one and one, respectively. Both embeddings are faithful and unital, but their unique normalized traces take values $1/2$ and $1/3$ on that projection. No nonzero finite common unital representation exists, as equality on $D$ would require a common dimension $N$ with common subspace rank simultaneously $N/2$ and $N/3$. There is no common tracial state either. Nevertheless two infinite amplifications of the local representations have both restricted multiplicities countably infinite and so can be aligned by a unitary. This is a genuine faithful compatible Hilbert model, not the zero algebra. It demonstrates why finite-dimensional RFD and faithful representation in arbitrary dimension must be distinct questions even on one edge.

Conversely a common positive integer vector of edge restrictions lets one align local representations along a tree with no independent-cycle constraint. The proof of the finite-tree norming theorem below upgrades a common representation into a separating family by tracking finite trajectories. It is the combination of integer multiplicities and absence of holonomy that is decisive.

\section{Algebraic structure, duality and the limits of classification}
\subsection{Subobjects, congruences, products and spectra}
The two representation languages of Section 2 admit different subobjects. A norm-closed involutive subalgebra of a C*-algebra is itself a C*-algebra with the inherited norm; a unital subalgebra has the same identity, while a corner $pAp$ has identity $p$. The corner operation is important in interpreting an event as a local system. A norm-closed two-sided ideal $I$ is automatically selfadjoint, and the quotient Banach *-algebra $A/I$, with quotient norm, again satisfies the C*-identity. Consequently the congruences relevant to C*-homomorphisms are precisely the closed two-sided ideals, not arbitrary algebraic congruences. The direct product of an arbitrary family is the bounded product (with supremum norm); the direct sum consists of families vanishing at infinity and is generally nonunital. The tensor product and free product instead implement independence of different kinds. They are not substitutes for the direct product, in which every coordinate is itself a model.

For unital commutative algebras, the spectrum is the compact Hausdorff space of unital characters in the weak-* topology. Gelfand duality is contravariant: a unital *-homomorphism $C(X)\to C(Y)$ is pullback along a unique continuous map $Y\to X$. Closed ideals of $C(X)$ are the functions vanishing on a closed subset, and quotients are restriction algebras on that subset. Thus surjective homomorphisms correspond to closed embeddings of spaces, while injective homomorphisms correspond to surjectivity of the underlying continuous map. This explicitly reverses arrows; in particular a pushout of commutative C*-algebras corresponds to a pullback of compact Hausdorff spaces. A \emph{full noncommutative} amalgam of commutative factors need not itself be commutative. That fact accounts for the difference between the category of commutative C*-algebras and the larger category in which the hypergraph constructions below are taken.

The 1936 analysis of quantum propositions by Birkhoff and von Neumann \cite[Sections 9--11]{bvn} distinguishes orthocomplemented lattices of experimental properties from Boolean algebras under jointly compatible observations. It is important not to read a modern assertion of universal modularity of the infinite-dimensional closed-subspace lattice into the historical finite-dimensional/projective-geometric motivation: closed sums introduce their own analytical constraints. The Gelfand--Naimark representation theorem and the positive-functional construction associated with Segal \cite{gn,segal} instead supply representations of associative normed involutive algebras. The modern GNS proof in Section 3 makes the exact ingredient we need explicit: positivity and a C*-norm bound on left multiplication. No correspondence between all abstract OMLs and associative C*-algebras follows from this theorem.

Noncommutative representation classification has more than one possible output. In separable type-I situations, irreducible representations and primitive ideals are central invariants; in a simple algebra the primitive ideal space can be a single point while the algebra still has highly nontrivial internal structure. Akemann--Weaver \cite[Theorem 5]{aw} show that, under the diamond principle, a unital C*-algebra with one equivalence class of irreducible representations need not be an algebra of compact operators. Their construction is a transfinite sequence of simple separable unital subalgebras, identifying anticipated pure-state representations via extensions while preserving a particular pure state's unique extension. The limit is nonseparable. The consistency hypothesis and the cardinality of the generating set are essential to the stated result; it is not a counterexample to the separable solution of Naimark's problem. More modestly, even the finite-dimensional classification in Section 3 requires distinction between isomorphism of unmarked algebras and simultaneous unitary equivalence of marked representations.

\subsection{Tensor products, commuting representations, and complete positivity}
For two unital algebras $A,B$, the algebraic tensor product has a spatial norm $\|\cdot\|_{\min}$, calculated in faithful tensor-product representations, and a maximal norm $\|\cdot\|_{\max}$, defined by all pairs of commuting *-representations on a common Hilbert space. Every C*-cross norm lies between them. A commutation relation imposed between every element of two subalgebras therefore defines the maximal tensor problem, whereas realization on two independent tensor factors defines the spatial problem. Nuclearity of $A$ means equality of these two norms with every partner $B$. Exactness means preservation of short exact sequences by minimal tensoring with $A$:
\[
 0\longrightarrow A\otimes_{\min}I\longrightarrow A\otimes_{\min}B
 \longrightarrow A\otimes_{\min}(B/I)\longrightarrow0.
\]
This exactness property is not the exactness of a collection of defining identities in an approximate matrix model.

Kirchberg's result concerning $C^*(F)\otimes B(H)$, for $F$ a free group, gives equality of minimal and maximal norms for that particular partner. Pisier \cite[Theorem 7]{pisier} obtains a permanence theorem for free products of algebras with that tensor equality. The proof factors tensors in alternating word spaces through Haagerup tensor products and uses matrix norm estimates in $B(H)$. It does not identify every spatial and commuting model of every quantum relation. The later negative resolution of Connes' embedding problem, accounted for below via synchronous correlations and the nonlocal-game gap theorem, supplies a separate boundary. In particular, equality of tensor norms with one specified algebra cannot be promoted to nuclearity or to equality of tensor norms for two arbitrary free group algebras.

A second distinction concerns the maps rather than the algebras. A unital completely positive (ucp) map preserves matrix positivity at every level, but need not preserve multiplication. If $\phi$ is ucp and $p$ is a projection such that $\phi(p)$ is a projection, then $\phi$ is multiplicative on left and right products involving $p$ (the multiplicative-domain argument). For clarity, let $\phi(a)=V^*\pi(a)V$, with $V$ an isometry by Stinespring's theorem. Since
\[
 \phi(p)-\phi(p)^2=V^*\pi(p)(1-VV^*)\pi(p)V=0,
\]
one has $(1-VV^*)\pi(p)V=0$. Taking adjoints gives
$V^*\pi(p)=V^*\pi(p)VV^*$, and hence
$\phi(pa)=\phi(p)\phi(a)$ and $\phi(ap)=\phi(a)\phi(p)$.
Thus a ucp map preserving the projection property on an entire generating family is a *-homomorphism on its generated algebra. Merely preserving the sums of effects is much weaker.

Order-zero cp maps are another important intermediate category. By definition they send orthogonal positive elements to orthogonal positive elements. Winter--Zacharias \cite[Theorem 2.3]{wzorder} show that, if $C=C^*(\phi(A))$, a cp order-zero map has a factorization
\[
 \phi(a)=h\rho(a),\qquad h\in M(C)_+\cap C',\quad
 \rho:A\to M(C)\cap\{h\}'\text{ a *-homomorphism}.
\]
Here $\|h\|=\|\phi\|$; if $A$ is unital one can take $h=\phi(1)$. The proof identifies a support homomorphism using the positive weight and functional calculus, including the unitization step in the nonunital case. Contractive order-zero maps therefore correspond to *-homomorphisms on cones $C_0((0,1])\otimes A$. Tensor products and matrix amplifications of such maps are order zero. This factorization explicitly identifies the obstruction to genuine projection maps: $h\rho(p)$ is not generally a projection, although it preserves orthogonality. If $h$ is the identity, the factorization is a *-homomorphism. These objects allow approximation and decomposition theorems while keeping the difference between PVMs and POVMs visible.

Atkinson's graph-product theorem \cite[Theorem 3.1]{atcp} constructs ucp maps on graph products from compatible local maps. For a fixed graph and chosen states, one assigns products of the map values to reduced words of centered elements. A reduction of positivity to finite word matrices and a combinatorial length induction extend the formula to a ucp map. Here adjacent vertex ranges commute; one does not identify an edge subalgebra as in literal shared-boundary amalgamation. Blanchard--Dykema \cite[Theorem 1.3]{bld} give the complementary result for reduced amalgams: compatible inclusions and expectations with faithful GNS representations allow the reduced product inclusion to be constructed through Hilbert-module norms. This shows why expectation alignment is an additional datum in reduced gluing, not an automatic property of a full universal diagram.

\subsection{Regularity versus finite representability}
The K-theoretic and tracial classification programme supplies a very different notion of complexity from the word length and the interface ranks studied in the second half of this survey. Nuclear dimension is a covering-dimension analogue defined by approximating the identity through finite-dimensional algebras $F=\bigoplus_{i=0}^nF_i$ with completely positive contractive incoming map and an outgoing map whose restriction to each $F_i$ is contractive order zero. The sum of the outgoing components need not be contractive, unlike decomposition rank. Winter--Zacharias \cite[Propositions 2.3 and 2.9]{wznuc} prove permanence under direct sums, tensor products, quotients and, for an extension $0\to I\to E\to B\to0$,
\[
 \max(\dim_{\mathrm{nuc}} I,\dim_{\mathrm{nuc}} B)
 \leq\dim_{\mathrm{nuc}}E
 \leq \dim_{\mathrm{nuc}}I+\dim_{\mathrm{nuc}}B+1.
\]
Their extension proof lifts order-zero components via projective cones and uses approximate units to separate the ideal part. In the particular unital extensions of Kirchberg algebras by separable stable AF ideals, Easo and coauthors \cite[Theorem 1]{easo} improve the estimate to nuclear dimension one by an approximate central finite-spectrum partition with two order-zero quotient contributions. The proof is a refinement of approximation, not an exact finite-dimensional realization of all quotient and ideal elements simultaneously.

The number of colors and the nature of the coefficients matter. Castillejos \cite[Theorem 14]{cast} proves that if there is a uniform bound on the number of contractive order-zero maps in convex-combination cpc approximations of the identity, then the algebra is AF. Compactness of the coefficient simplex lets one retain a fixed list of positive weights; the orthogonality-preserving pieces then force finite-dimensional approximation of the stronger AF kind. This condition is stronger than merely having finite nuclear dimension. Blackadar--Kirchberg \cite[Theorem 4.5]{bkstrong} distinguish strong NF (generalized inductive systems with complete-order embeddings) from ordinary NF; for separable algebras strong NF is equivalent to nuclearity and inner quasidiagonality. Their proof uses finite-rank projections in appropriate central summands of the bidual and completely positive approximation. None of AF, NF or quasidiagonality says that an infinite simple algebra admits a nonzero finite-dimensional *-representation.

The relationship of nuclear dimension to tensorial absorption is itself a major theorem. Winter \cite[Corollary 6.3]{winterZ} shows that a separable simple nonelementary unital algebra of finite nuclear dimension absorbs the Jiang--Su algebra $\mathcal Z$. The key mechanism combines tracial comparison and divisibility with local finite nuclear dimension to construct the required central structure. Elliott, Niu, Santiago and Tikuisis \cite[Corollary 3.20]{ens} obtain decomposition rank at most two for $\mathcal Z$-stable locally subhomogeneous algebras. Their proof approximates by noncommutative cell complexes and controls decomposition rank through dimension-drop tensor embeddings. These results motivate the use of K-theoretic and tracial invariants, but only in the corresponding regularity classes.

For orientation, the modern unital classification theorem, in Carri\'on--Gabe--Schafhauser--Tikuisis--White \cite[Theorem 9.9]{class}, concerns unital simple separable nuclear $\mathcal Z$-stable C*-algebras satisfying the UCT. An isomorphism of the appropriate ordered K-theory and affine trace invariant is realized by a *-isomorphism. Their approach lifts the invariant to a more refined morphism invariant and classifies embeddings up to approximate unitary equivalence before implementing the algebraic isomorphism. It is neither a classification of all universal projection algebras nor a claim that just the ranks of projections in a finite presentation suffice. In particular, the projection-order profiles considered later lack both full K-theory and tracial data; even their completeness as invariants for forced orders is a much more narrowly targeted question.

Some links to geometric classification persist even beyond algebraic graphs: Conley et al. \cite[Theorem 5.3]{conley} show that free minimal Cantor actions of countably infinite amenable groups admitting sufficiently invariant clopen tower decompositions produce $\mathcal Z$-stable crossed products. The proof uses F\o lner towers to construct approximately central matrix order-zero maps and then comparison. This is an example where a special geometric partition does control the analytic algebra, but without the dynamical hypotheses it provides no transfer theorem for arbitrary graphs of projections.

\subsection{Repairing relations and the distinction of stability notions}
A universal presentation by finitely many bounded relations may be unstable: for each $\varepsilon>0$ there can be approximate solutions with no exact solution within a specified fixed distance. The strongest elementary repair theorem (one almost projection) was noted earlier. For simultaneous commuting matrices, more subtle invariants intervene. Semiprojectivity of $A$ says that every *-homomorphism $A\to B/\overline{\bigcup I_n}$ for increasing closed ideals admits a lift to one $B/I_n$; matricial semiprojectivity tests lifting for a bounded product of matrices modulo its direct sum. Neither general property is automatic for finitely presented C*-algebras.

Sørensen--Thiel \cite[Theorem 1.2]{sor} characterize ordinary semiprojectivity of $C(X)$ for compact metrizable $X$: precisely the absolute neighborhood retracts of covering dimension at most one. Sufficiency uses a graph core followed by attachment of line segments, allowing one to lift K-theoretic data at the initial stage and extend the lift without descending further in the quotient system. Enders--Shulman \cite[Theorem 4.1]{end} give a different criterion for finite-dimensional compact metrizable $X$:
\[
 C(X)\text{ matricially semiprojective}
 \quad\Longleftrightarrow\quad
 \dim X\leq2\ \text{and}\ \check H^2(X;\mathbb Q)=0.
\]
Here $\check H^2$ denotes \v{C}ech cohomology (not singular cohomology for arbitrary compact metrizable spaces). Their necessity proof detects obstructions through closed subsets and their cohomology; sufficiency uses finite CW approximations and K-theoretic torsion restrictions. The two theorems are not equivalent. For example, the disk has dimension two and vanishing rational second \v{C}ech cohomology, while the two-torus has nonzero second cohomology. These are precise boundaries for repair of commuting coordinate matrices, not sufficient hypotheses for arbitrary noncommuting relations.

Loring \cite[Theorems 3.2 and 3.4]{loring} proves semiprojectivity of a specific algebra used in K-theory and projectivity of a related universal algebra defined by two orthogonal positive contractions and a positive contraction block matrix. The mechanism is to lift orthogonal contractions, factor the mixed block, and make a spectral-cut correction in a sufficiently late quotient. Hadwin--Shulman \cite[Theorem 11]{hslift} moreover show that countable commuting projections in a quotient of a unital real-rank-zero algebra admit a commuting lift; they refine finite partitions in projection corners and build compatible lifts. The latter is a specific projection-lifting result, not a claim that every projection in an enveloping bidual has an internal approximant satisfying prescribed endpoint orders.

The tracial stability theorem of Hadwin--Shulman \cite[Theorems 3.8 and 3.10]{hs}, under separability, tracial nuclearity and relevant trace hypotheses, relates stability to approximation of traces by true homomorphisms into matrices of all sufficiently large sizes. The key ingredient is approximate unitary conjugacy of homomorphisms in hyperfinite tracial representations and lifts in finite factors. Their counterexample of a nuclear RFD algebra that is not matricially tracially stable is important: norm separation by finite-dimensional representations does not prescribe how those representations approximate an arbitrary specified trace. Atkinson \cite[Theorem 2.9]{atstable} obtains stability for graph products of the specified pincushion class, with commutative vertex factors except at permitted pins and suitable real-rank-zero target classes. This is a genuinely graph-sensitive correction theorem, but its commuting-edge graph product is not our literal shared-algebra amalgam.

These distinctions lead to a concrete research criterion. To extract an exact finite witness from an approximate model, one needs a repair modulus for the \emph{entire} defining relation family and an estimate that the repairs preserve the designated nonzero norm or expectation gap. If a polynomial $f$ has coefficients $c_w$ and all generators are contractions, then for two tuples with $\max_i\|X_i-Y_i\|\le\eta$ the telescoping product estimate is
\[
 \|f(X)-f(Y)\|\leq\eta\sum_w |c_w|\,|w|.
\]
Thus a norm witness $\|f(X)\|\ge g>0$ survives an exact-relation repair whose error times the displayed coefficient-weighted word length is less than $g$. The real obstacle is obtaining that modulus for a specified class, not the elementary final estimate. It may depend on the representation dimension; a uniform modulus as the dimension grows is a stronger demand.

\subsection{Continuous versus algebraic theories and effective presentations}
An algebraic identity $f=0$ for every evaluation, an approximate universal sentence in continuous logic, and a word equality in a fixed presented algebra are separate tasks. In a bounded language, geometric sequences and norm inequalities can be expressed using suprema and infima over unit balls; the resulting theories retain numerical information absent from the finite projection lattice. Farah et al. \cite[Proposition 6.5.1]{modelca} show that a strongly self-absorbing algebra $D$ is existentially closed within the class of unital algebras embeddable in an ultrapower of $D$, and in particular the rational UHF algebra is existentially closed in the unital MF class. Their proof uses unitary conjugacy of embeddings of $D$ into its ultrapower and the elementary diagonal embedding. It is not a model completeness theorem for arbitrary unital C*-algebras. Similarly the ultrapower isomorphism criterion of Farah--Hart--Sherman \cite[Theorem 5.6]{fhs2} involves stability of the full separable metric theory and cardinal saturation. It gives no algorithm for the finite-presentation word problem.

Commutative spectra already demonstrate the difference between elementary and isomorphism classification. Eagle--Goldbring--Vignati \cite[Theorems 2.1 and 2.3]{eagle} identify the pseudoarc as co-existentially closed by expressing chainability as a sequence of universal types of its continuous-function algebra, and applying a forcing construction within the theory of continua. This uses the shared universal theory of nondegenerate continua and cannot be read as all continua being homeomorphic. Kunnawalkam Elayavalli--Schafhauser \cite[Theorems 1.1 and 4.1]{tarski} prove, in contrast, that reduced free group C*-algebras of distinct free ranks have different elementary theories. The key is their Theorem 1.2: in a simple unital unique-trace algebra $A$ with strict comparison, if a unitary $u\in A$ has $[u]_1=0$, for every $\varepsilon>0$ there are selfadjoint $h,k\in M_2(A)$ with $\|h\|,\|k\|\le\pi$ such that $\|u\oplus1-e^{ih}e^{ik}\|<\varepsilon$. This is a two-exponential approximation after $2\times2$ amplification, not a uniform exponential factorization within $A$ itself. Trace-kernel extensions and stable uniqueness implement the amplified decomposition. The induced comparison maps for $K_1$ of products and ultraproducts are isomorphisms (Theorem 4.1, Corollary 4.2), and ranks of reduced free groups are thereby distinguished. It is a result about reduced C*-algebras in the metric elementary language, not an equational distinguishing term for arbitrary presentations.

Computability of a presented algebra is still another property. Fox--Goldbring--Hart \cite[Theorem 13]{fox} prove that, if a locally universal C*-algebra has a computable presentation, every computably weakly stable presentation is computable. Their proof supplies decreasing rational upper norm bounds from a computably enumerable relation set; witness search in the locally universal computable algebra supplies increasing lower bounds after applying the effective repair condition. The latter condition is essential and the locally universal computability assumption is not established merely by existence of a locally universal algebra. Goldbring \cite[Corollaries 4.2--4.3]{gold} shows that suitable strongly absorbing and computably presented algebras admit computable isomorphisms implementing the approximate intertwining when the units and relevant tensor product presentations are computable. These results explain why the exact semialgebraic finite-size algorithm below is much more narrowly specified than an algorithm for all finitely presented C*-algebras.

\section{Three structural comparison axes}
\subsection{Order recovery, projection completion and associative orientation}
The projection order, the ordered selfadjoint part, and the full associative algebra are different invariants. Sait\^o and Wright \cite[Theorems 1.5 and 2.5]{r100} characterize AW*-algebras by monotone completeness of each maximal abelian selfadjoint algebra; in the countable version unitality and monotone sequential completeness of the maximal abelian algebras give the Rickart property. For the latter implication, if $xz=0$ then roots of $zz^*$ in a suitable maximal abelian algebra have a supremum projection annihilated by $x$. The annihilator projections are upward directed (use the spectral support of their sum); a greatest such projection $f$ is obtained by the chain argument and Zorn's lemma. Consequently $xz=0$ iff $z\in fA$. In an arbitrary C*-algebra, the analogous support in $A^{**}$ need not belong to $A$ at all. Neither property should be identified with complete orthomodular representation of every abstract finite diagram.

Akemann--Bice \cite[Sections 2.3--2.4, Theorem 3]{r94} make this distinction concrete in their lattice of hereditary subalgebras: these correspond to open projections in the enveloping von Neumann algebra. Suprema of open projections are inherited from the enveloping projection lattice, but infima may require taking the interior of the bidual infimum. Closed ideals correspond to central open supports. Their pseudocomplement analysis employs functional-calculus cutoffs and polar decomposition to detect nonorthogonality. Thus one has several distinct notions of a boundary event: an actual projection, an open support, or a central ideal support. A decision procedure using the first cannot silently replace it by the third. In real rank zero, Bice's projection-lifting theorem \cite[Theorem 3.4 and Corollary 3.5]{r54} does yield an actual projection in an order interval above a quotient projection. If $\pi:A\twoheadrightarrow B$ and $q\leq\pi(P)$ for projections $q,P$, choose a selfadjoint lift $s$ of $q$ and cut $PsP$ between positive spectral thresholds. Real rank zero supplies a projection trapped between the cuts and therefore in the corner $PAP$, with image exactly $q$. This theorem depends on a quotient and a corner in the \emph{same} algebra; it is not a lift of arbitrary bidual separators across two unrelated prescribed embeddings.

Archbold--Gogi\'c \cite[Theorem 3.22]{r69} analyze when the center of a quotient equals the image of the center, identifying a largest weakly central ideal from maximal-ideal data. This controls a center-surjectivity problem, not the simultaneous existence of a projection between two endpoint inequalities. Pasnicu--Phillips \cite[Theorem 1.8]{PP} relate the weak ideal property to compact-open primitive ideal topology; additional hypotheses are needed for converse implications. Kaftal, Ng and Zhang \cite[Theorem 1.1]{r57} characterize positive multipliers which are strict sums of projections for sigma-unital simple purely infinite algebras, using block decompositions and the essential norm. Strict convergence cannot be substituted for a finite projection sum. These results isolate hypotheses that may change the profile problem of the later sections: quotient projection lifting, central lifting and strict sums are not the same mechanism.

Even if the full order of commutative contexts is given, associative orientation is a further issue. Hamhalter--Turilova \cite[Theorem 2.1]{r72} reconstruct the Jordan structure of JBW algebras from the ordered associative subalgebras under their exclusions of type $I_2$ and the exceptional two-dimensional case. The Jordan product $a\circ b=(ab+ba)/2$ is unchanged by passage to the opposite algebra. Phillips--Viola \cite[Theorem 5.6]{r81} construct a simple separable exact C*-algebra with unique trace which is not isomorphic to its opposite. Their contradiction is especially instructive: an opposite isomorphism preserves the unique trace, hence induces one on its GNS factor, constructed to forbid precisely that isomorphism. Thus even complete selfadjoint Jordan information cannot generally recover a chosen orientation of multiplication. The two-projection normal form of Halmos \cite[Theorem 2]{halmos}, displayed in Section 3.3, demonstrates the loss of numerical data even for two events. An order-only invariant does not record the spectrum of the positive cosine operator. Trivial kernel is also not bounded invertibility, a distinction which will be critical for finite gap constraints.

\subsection{Inductive classification, comparison and regularity}
Finite-dimensional structure is explained by matrix block multiplicities; the transition matrices for AF algebras retain this data through increasing finite-dimensional approximants. Amini--Elliott--Golestani \cite[Theorems 3.11 and 4.1]{r79} formulate the classification as a strong functor to Bratteli diagrams (with appropriately quotiented morphisms). Telescoping diagrams and multiplicity premorphisms implement intertwining. The corresponding ordered Bratteli category for pointed essentially minimal totally disconnected dynamics \cite[Theorem 3.10]{r99} uses Kakutani--Rokhlin refinements and records factor maps contravariantly. These are models of what an effective global invariant should accomplish: it must recover morphisms and isomorphisms, not only list local numerical constraints. For finite graphs of marked algebras with cycles, the missing relative transports are precisely not determined by the separate multiplicity matrices.

Schafhauser \cite[Theorem A]{r73} shows that a separable exact UCT algebra with a faithful amenable trace embeds trace-preservingly into a simple unital AF algebra with unique trace. Trace values determine a simple dimension-group target; K-theoretic lifting then produces the embedding. This is an infinite AF ambient system, not a finite-dimensional faithful host. For topological graph algebras generated by compact graphs with no sinks, Schafhauser \cite[Theorem 6.7]{r84} obtains equivalence of AF embeddability, quasidiagonality, stable finiteness and finiteness with a precise vertex pseudoloop condition and injective source map. The finite case reduces to dynamics on the infinite-path space. These contrasting examples clarify why classification of genuine graph C*-algebras cannot replace a solution of arbitrary literal chart gluing.

The Cuntz semigroup $\mathrm{Cu}(A)$ uses comparison of positive elements in the stabilization, not just projections. An element $a$ is Cuntz below $b$ if it is a norm-limit of $x_n^*bx_n$. Coward--Elliott--Ivanescu \cite[Theorem 2]{r80} build the equivalent countably generated Hilbert-module invariant and prove compatibility with sequential inductive limits. Compact containment is the finite approximation device: a submodule on which a compact endomorphism acts as identity can be detected at a finite stage. Ortega--R\o rdam--Thiel \cite[Propositions 4.10 and 4.13]{r75} connect positive-element comparison with module and open projection comparison. These comparisons can identify inequivalent actual embedded projections after partial isometries are allowed, so they lose ordered-position information. For the simple AH setting with stable rank one and strict comparison studied by Brown--Perera--Toms \cite[Theorem 5.3]{r74}, dimension functions of positive Cuntz classes recover bounded strictly positive lower-semicontinuous affine trace functions; the proof approximates trace functions across stages and uses comparison. Toms \cite[Theorem 4.5]{r76} gives stability of strict comparison under the specified vanishing radius-of-comparison condition in inductive limits. Robert--R\o rdam \cite[Proposition 4.1]{r95} quantify divisibility of the unit class by considering $mx\le[1]\le nx$ in $\mathrm{Cu}(A)$ and prove existence of the asymptotic ratio using integer rescaling. None of these invariants, without a separate order-reflection theorem, imply literal interpolation of given endpoint projections.

For comparison with the regularity theory discussed earlier, Castillejos--Evington \cite[Theorem 7.2]{r85} prove decomposition rank at most one for simple separable nuclear $\mathcal Z$-stable stably finite algebras with quasidiagonal traces on every nonzero hereditary subalgebra of the stabilization. The argument passes stably either to a unital model or to a stably projectionless model, applying approximately multiplicative trace approximations. In a projection-poor model, the dimension invariant is meaningful even when ordinary projection signatures are trivial. The exact finite norming dimensions studied below are consequently not alternative definitions of nuclear dimension or decomposition rank.

\subsection{Free, tensor, reduced and graph products}
The exact full product over the scalars and the reduced product carry different universal properties. Hadwin \cite[Theorem 7]{r9} treats unamalgamated free products in a cardinal generalization of RFD; Klep--Vinnikov--Vol\v ci\v c \cite[Proposition A.2]{r34} establish algebraic residual finite-dimensionality under free products of RFD involutive algebras. The latter concerns separation of algebraic elements rather than norming the analytic completion. Boca \cite[Proposition 13]{r61} proves QD permanence for a full unital free product over scalars by compression of norming representations and extension of completely positive maps. Davidson--Kakariadis \cite[Theorem 3.1]{r63} give a direct proof of the compatible ucp-map extension theorem on full amalgams: common restriction dilations are aligned by Stinespring uniqueness, the representations enlarged to a common carrier, and the resulting full representation compressed. The common carrier need not have finite dimension.

Courtney--Shulman \cite[Theorem 2.6]{r29} obtain RFD full amalgams of separable strongly RFD algebras over central subalgebras. Irreducible representations turn the central overlap into a character, and the fiber quotients remain RFD under strong RFD. Plain RFD does not imply RFD of its central-fiber quotients. Shulman \cite[Theorems 6.7 and 6.9]{r62} finds an analogous full group-algebra result for amenable groups with compatible finite quotient filtrations on identified finitely generated central subgroups; matching characters in finite quotients is an additional requirement. For comparison, Schafhauser \cite[Theorem 1.3]{r90} proves MF of the reduced group algebra of amalgamated free products of amenable groups over a common normal subgroup. Approximate finite-dimensional unitary uniqueness permits matching the shared subgroup, then quotient approximations ensure the reduced norm/trace condition. Neither conclusion implies the other for an arbitrary amalgam.

The norm rather than moment hierarchy has a deep source of finite approximations in random matrices. Haagerup--Thorbj\o rnsen \cite[Theorem A, Section 7]{r86} establish almost sure strong convergence of independent normalized Gaussian selfadjoint matrices to a semicircular system: $\|f(X^{(n)})\|\to\|f(x)\|$ for every noncommutative polynomial $f$ in a faithful semicircular representation. Resolvent estimates via matrix linearization give spectral control beyond convergence of mixed moments. Their reduced free-group consequences are MF approximations; the coordinate matrices need not represent the reduced group algebra. Haagerup--Schultz--Thorbj\o rnsen \cite[Corollary 2.5]{r87} provide an algebraic linearization statement: all matrix-level selfadjoint linear pencil spectral inclusions between tuples imply a surjective *-homomorphism between their generated algebras. One must test arbitrary matrix coefficients; scalar linear pencil spectra are not the prescribed condition. Hadwin--Li--Shen--Wang \cite[Theorem 3.3.2]{r93} give MF of reduced free products of two separable unital AH algebras with faithful traces, by reduction through homogeneous stages to AF products and norm estimates. Li--Hadwin--Li--Ma--Shen \cite[Theorem 1 and Corollary 2]{r37} give a sufficient QD result for full amalgams from compatible completely positive approximations, in particular for AF factors with faithful agreeing traces over a common finite-dimensional algebra. Those two results treat different ambient products, and neither identifies all homomorphisms of the literal chart colimit.

For graph products prescribing commutation at edges, Caspers--Fima \cite[Theorem 2.15 and Corollary 2.17]{r91} preserve exactness by decomposition at a vertex into a reduced amalgam over the link, then induction from cliques (minimal tensor products). Caspers--Klisse--Larsen \cite[Theorems 6.1--6.2]{r92} instead study Hecke deformations of Coxeter systems. Reduced Hecke algebras embed in the nuclear uniform Roe algebra and are exact; for irreducible systems nuclearity is equivalent to the spherical or affine type, the nonaffine obstruction coming from an expected noninjective von Neumann free product. Suzuki \cite[Theorems 3.6 and 3.12]{r68} relates nuclearity with faithful trace to the Haagerup property, using finite-dimensional trace-preserving approximants in the GNS closure. Such permanence of approximation and exactness is not a finite model theorem for identified boundary algebras. Pisier \cite[Corollary 9.5]{r96} gives a quite different construction with approximate-multiplicative lifts and a joint limit of operator spaces, producing locally equivalent algebras with equality of min and max tensor norms for a prescribed partner. Equality for a particular tensor pair is weaker than nuclearity. The distinction is crucial in interpreting commuting quantum models.

\subsection{Universal presentations and repair in nonselfadjoint models}
Universal constructions also apply to operator algebras with multiplication but without a prescribed adjoint operation. Fima--Mandal--Patri \cite[Propositions 2.6 and 2.15]{r26} establish universal quantum families when the coefficient algebra is finite-dimensional; the matrix-factor case is described via the relative commutant in a free product. Under their finite-dimensional hypotheses RFD passes to the universal quantum homomorphism algebra. This illustrates the role of a carefully specified universal functor, rather than assuming all abstract colimits preserve residual finiteness.

In a nonselfadjoint setting there is a distinction between the maximal C*-cover and the C*-envelope. Clou\^atre--Dor-On \cite[Theorem 4.6]{r83} prove RFD of the maximal cover of a separable operator algebra admitting a residual finite-dimensional coaction of a suitably cancellative semigroup with finite decomposition property and a stipulated character. Finite-dimensional approximants followed by slicing with the character yield the requisite norm separation. Humeniuk--Ramsey--Thompson \cite[Theorems 3.14 and 3.15]{r89} show that infima of C*-covers with RFD can fail to retain RFD for finite C*-correspondences satisfying their stated unit-vector condition. The proof forms a nonzero projection from the shift's missing initial position and uses the shift translates to obtain matrix units of an infinite compact-operator subalgebra in the infimum cover. An RFD algebra cannot contain such a subalgebra: every *-representation of the compact operators into a finite-dimensional algebra vanishes. In the particular disc-algebra example the proper-isometry mechanism likewise obstructs RFD. Thus a choice of C*-completion is not merely a harmless detail of a nonselfadjoint presentation.

Shulman's lifting results for nilpotent contractions \cite[Theorem 5]{r78} and for polynomial contractions \cite[Theorems 9--12]{r77} identify special stable relations: $x^n=0,\|x\|\le1$ produces a projective universal algebra, with nilpotent lifts formed from nested positive cutoffs and norm control from proximinality. For the stated repeated-root class there is semiprojectivity and RFD. Brown--Pedersen \cite[Theorem 3.9]{r28} prove low-rank permanence for specified surjective inverse systems via compatible polar approximations. Neither gives uniform simultaneous repair of different boundary constraints. Fox \cite[Theorems 3.5 and 3.14]{r82} gives computability of finitely c.e. RFD presentations by combining semialgebraic lower norm bounds with enumerable upper norm bounds, and a separate simplicity-based computation. This complements the finite norming bound below: computability of a norm is an approximation theorem, whereas detecting whether a computable nonnegative real equals zero requires an additional decision mechanism.

\section{Quantum contexts, game algebras and moment limits}
\subsection{From ordinary PVMs to quantum inputs}
Finite hypergraph projection presentations provide a common language for contextuality and for synchronous games. Ac\'in--Fritz--Leverrier--Sainz \cite[Theorem 6.2.2]{r31} prove a hierarchy characterization of quantum contextual probabilities by moment positivity at all orders. Word entries are uniformly bounded by the projection relations and positivity; compactness of consistent finite coordinate conditions and GNS recover a projection model. Anoussis--Chatzinikolaou--Todorov \cite[Theorem 4.3]{r52} identify complete order isomorphism of two canonical operator systems with an exact dilation property from effects to projections. Stinespring compression is the decisive mechanism; it preserves the named effect probabilities, not multiplication on all unmarked elements. This is a precise distinction between two realization tasks, and avoids assuming that every effect-valued assignment necessarily dilates while preserving an arbitrary finite scenario.

For imitation games, Lupini et al. \cite[Theorem 5.3]{r64} connect exact finite quantum and certain maximally entangled strategy classes to finite-dimensional tracial representations of the game algebra. Joint allowed-answer projections and the Schmidt decomposition yield the tracial block realization. Sikora--Varvitsiotis \cite[Theorem 3.2]{r67} use positive semidefinite matrices with common positive sum and Hilbert--Schmidt pairing to describe two-party quantum correlations; Schmidt factorization and the inverse on the common support give the equivalence. A conic representation need not give a closed feasible set or strong duality. These exact equivalences are in typed correlation models, not in the entire class of all OMLs.

Quantum question and answer systems introduce matrix coefficients rather than only classical input labels. Brannan--Ganesan--Harris \cite[Corollary 2.8 and Theorem 4.10]{r60} describe quantum-to-classical game correlations through commutative and noncommutative coefficient algebras and PVM matrix entries; Todorov--Turowska \cite[Theorems 6.2--6.3]{r66} obtain quantum no-signalling correlations from states on appropriate tensor products of universal operator systems, using Choi positivity and linear marginal constraints. Brannan--Harris--Todorov--Turowska \cite[Theorem 4.3]{r65} give a trace characterization for concurrent quantum games, factoring through the game ideal via positivity. Goldberg \cite[Theorem 3.17]{r98} proves a symmetry theorem for synchronous quantum-commuting strategies on finite-dimensional resources using diagrammatic Cauchy--Schwarz: the two quantum functions coincide. The finite-dimensional resource hypothesis rules out interpreting this result as a finite model theorem for arbitrary commuting strategies.

Chatzinikolaou \cite[Propositions 3.2 and 3.6]{r71} isolates reflexive spaces of winning transformations for a specified hypergraph game model. The characterization uses common annihilation constraints on a finite basis and the corresponding pointwise reflexive hull. General projection orders impose additional geometric output requirements. Such spaces can support classification of a fixed winning model without providing a classification of every algebra defined by a diagram.

\subsection{Algebraic encodings and completeness of certificate systems}
Goldberg \cite[Theorem 4.1]{r97} identifies the algebraic synchronous linear constraint system game with a quotient of the associated solution-group algebra in which the central distinguished element is set to the appropriate root of unity. In one direction, commuting unitary group generators yield spectral idempotents for their joint assignments. In the other, Fourier sums of the assignment idempotents recover the generators and their defining products. This explains how group-theoretic finiteness obstructions enter projection C*-presentations. Passing to C*-completions requires bounded representations; existence of an algebraic representation with the correct involution is not by itself a norming-family theorem.

In the opposite direction, Bene Watts--Helton--Klep \cite[Theorems 1.1 and 4.3]{r70} characterize certain perfect commuting strategies by exclusion of $-1$ from a cone made from a left ideal, its adjoint and sums of Hermitian squares. The proof uses Hahn--Banach separation in an Archimedean setting and GNS with bounded generators. A toric subclass admits a simpler group-theoretic certificate, but the argument is not a finite termination theorem for arbitrary projection constraints. This supplies a useful division of labor between exact algebraic inconsistency, analytic positivity and representation construction.

The general convergence theorem of Pironio--Navascu\'es--Ac\'in \cite[Theorem 1]{r36} gives an all-order noncommutative polynomial optimization hierarchy under an Archimedean quadratic module: localizing matrices enforce the constraints, a ball inequality bounds mixed moments, diagonal compactness and the GNS construction recover operators. In the sparse case, Klep--Magron--Povh \cite[Theorem 4.2]{r35} combine a running intersection condition and flatness with irreducibility on overlaps to obtain a finite GNS representation. On intersections, equivalent local representations must be aligned, including their action on overlap Hilbert modules; rank extension alone does not provide this alignment. The irreducibility assumption matters and cannot be dropped in the general sparse theorem. These sources identify two complementary routes for finite projection diagrams: all-order existence can be certified by compactness, whereas finite exact models need some combination of flatness, alignment and stability. The gap examples later in this survey show why a fixed finite moment cut-off with local spectral inequalities cannot in general replace either route.

\section{Approximation classes and their historical development}
\subsection{Exact matrix models and their weaker approximations}
Write $\prod_n M_{k_n}$ for the bounded product of matrix algebras. The norm ideal $\bigoplus_nM_{k_n}$ consists of sequences tending to zero in operator norm. For a sequence of matrix evaluations with uniformly bounded generators, vanishing relation errors in norm gives exact relations in this quotient. A C*-algebra is MF if it embeds into such a quotient (in the separable setting considered here). RFD gives MF directly: choose finite matrix representations approximating the norm of successively more elements of a countable dense set, and use cumulative direct sums to preserve preceding norm data. The reverse direction is a lifting question. A norm quotient identity does not ensure that each coordinate tuple satisfies exact relations. If a presentation is stable in the required sense, one may hope to repair approximate tuples; without stability it is incorrect to infer exact models.

The tracial ideal is different: for normalized traces, sequences vanishing in $2$-norm are discarded. For each nonzero rank-one projection $p_n$ in increasing $k_n$, $\|p_n\|=1$ but $\|p_n\|_2=k_n^{-1/2}\to0$. Thus a norm witness can disappear in a tracial ultraproduct. A norm-quotient embedding is not on its own a prescribed trace approximation for a chosen trace, and conversely a tracially faithful limiting state need not norm every word uniformly in each approximation. The distinction affects both quantum correlations and the semialgebraic finite witnesses considered later.

Quasidiagonal approximations employ completely positive contractions with approximate multiplicativity in norm and approximate norm preservation on finite sets. An RFD separable algebra has such approximations using exact *-homomorphisms. A faithful amenable trace and a quasidiagonal trace have different definitions: the former uses completely positive approximations with tracial $2$-norm multiplicativity; the latter requires norm multiplicativity. Tikuisis--White--Winter \cite[Theorem A]{r23}, with Schafhauser's subsequent primary proof \cite{schaf}, establish the theorem for faithful traces on separable nuclear UCT algebras. Gabe \cite{gabe} treats the separable exact UCT setting under amenable-trace hypotheses. These results concern approximation of specified traces, not exact finite-dimensional point-separation. For instance an infinite simple UHF algebra cannot have a nonzero finite-dimensional representation (simplicity would make it injective), despite its transparent increasing finite-dimensional approximation. Conversely RFD free products need not be nuclear; the free-group full algebra is an early illustration of a striking difference between exact matrix separation and classical commutative representation.

\subsection{Stability is an additional condition}
The relevance of stability can be seen for a single almost-projection. Let $a=a^*$ and suppose $\|a^2-a\|\le\epsilon<1/4$. Each $t\in\sigma(a)$ satisfies $|t(t-1)|\le\epsilon$, implying it is within $2\epsilon$ of either $0$ or $1$ (for $t\in[0,1]$ this follows from $\min(t,1-t)\le 2t(1-t)$, and outside the interval the bound is stronger). Thus the spectral cut at $1/2$ is a projection in $C^*(1,a)$ within $2\epsilon$ of $a$. For an entire finite family with coupled equations, applying this correction separately may destroy the coupled relations. Even retaining that each tuple element is a projection does not repair noncommuting polynomial constraints, shared boundaries, or prescribed meets.

Hadwin--Shulman \cite{hs} develop tracial stability of C*-relations via liftings from tracial ultraproducts. Their results distinguish tracial from norm stability and impose additional hypotheses on the ambient algebras. The point for the present survey is not that every finite relation is stable, but precisely how a lifting condition could interact with an exact graph transport criterion. For instance if every local approximate representation lifts individually, there is still a synchronization problem when the two repairs move the same boundary by different unitaries. On a tree one can choose a transport recursively after compatible restrictions are verified; on a graph with cycles there must be one simultaneous choice. A local perturbation modulus is not an exact global compatibility theorem.

\subsection{Two distinct kinds of graph C*-algebra}
A directed graph C*-algebra is generated by vertex projections and edge partial isometries, with Cuntz--Krieger relations. A graph of algebras in this paper instead has a unital algebra at each vertex and unital inclusions of shared algebras at each undirected edge. It may be presented as a literal colimit, or with additional stable unitaries implementing conjugacy. These definitions are not special notational variants of one another. In particular, for directed graphs with finitely many vertices and edges Bellier--Shulman \cite[Theorem 4.4, v3]{bs} characterize RFD by the absence of an entry to a cycle; that statement does not classify our literal graphs of prescribed charts. Conversely a finite tree of charts may fail to have compatible finite-dimensional traces even though it has no combinatorial cycles, as in the matrix example above.

The historical path through Choi's free-group result \cite{choiFree}, Exel--Loring's theorem on free products \cite{el}, Brown--Dykema's matrix amalgamations \cite{bd}, and Armstrong--Dykema--Exel--Li \cite{adel} accordingly supplies a sequence of increasingly structured exact representation problems. Choi's theorem is about the full free-group C*-algebra, not arbitrary quotients by relations. Free products over the scalars preserve RFD; an incompatible restriction condition can already invalidate the corresponding assertion for amalgamation over a nontrivial finite-dimensional algebra. Later work including Korchagin's theorem for separable commutative factors \cite{kor} and Li--Shen's MF work \cite{ls} gives different sufficient hypotheses and target approximation properties. Our aim is to identify the prescriptive interface conditions under which these techniques recover actual finite-dimensional projection models, rather than to conflate all approximation classes.

\subsection{A comparison of finite representation tasks}
The following table records the target of each test. It is a table of logical distinctions, not inclusion equivalences between every pair of rows.
\begin{center}\small
\begin{tabular}{p{0.28\linewidth}p{0.29\linewidth}p{0.27\linewidth}}
Question & Certificate & Missing inference\\\hline
nonzero universal relation algebra&one nonzero representation&faithfulness on named labels\\
RFD&norm-separating matrix homomorphisms&one fixed finite faithful host\\
MF&norm-matrix quotient embedding&exact relations in coordinates\\
tracial approximation&all-order moments with a trace&operator-norm separation\\
faithful weak event model&projection labels and orthogonal sums&order reflection and meets\\
faithful strong lattice model&meet, join and complement preservation&bounded dimension or quantitative gap
\end{tabular}
\end{center}
For example, one nonzero representation of a universal projection algebra may identify many source labels; finite orthosum relations do not by themselves require these labels to be different. If $p_i\ne p_j$ is imposed as an additional witness condition, one may use a state with $\phi((p_i-p_j)^2)>0$, or require a prescribed positive norm threshold. Nonzero and norm-gap certificates are not equivalent uniformly across all tuples. If each distinct pair has its own faithful witness, a finite direct sum realizes all pair differences simultaneously, provided the intended class permits finite sums. Fixed multiplicity ratios and specified normal target types may forbid that operation.

\section{Synchronous game algebras and the tracial boundary}
A finite synchronous game has question set $X$, answer set $A$ and a predicate $\lambda(a,b,x,y)\in\{0,1\}$ prohibiting different answers when both questions coincide. The associated algebra is generated by projections $e_{x,a}$ forming a PVM for each $x$, with
\[
 e_{x,a}e_{y,b}=0\quad\text{whenever }\lambda(a,b,x,y)=0.
\]
This is an important instance of a finite projection presentation rather than a new definition of a quantum correlation. Helton--Meyer--Paulsen--Satriano \cite{hmps} study different winning classes through representations of the game algebra, while So\l tan \cite{soltan} places synchronous game algebras in the universal-quantum-family setting. The precise distinction between a nonzero universal C*-algebra, a trace on that algebra and a matrix trace is essential. In particular a nonzero C*-algebra can lack tracial states altogether.

To see the basic tracial construction, start with a representation of the relation algebra with a tracial state $\tau$. After passing to its GNS representation, left multiplication by $e_{x,a}$ and right multiplication by $e_{y,b}$ give commuting projections; boundedness of right multiplication follows from traciality and positivity. Their joint probabilities in $[1]$ are $\tau(e_{x,a}e_{y,b})$. This expression is nonnegative since
$\tau(e_{x,a}e_{y,b})=\tau(e_{x,a}e_{y,b}e_{x,a})$, and the probabilities sum to one. All prohibited pairs vanish by the algebraic relations. If the trace is normalized matrix trace, use the matrix Hilbert space with vector $N^{-1/2}I$ and the same left/right multiplication; this is a finite tensor-product representation. For a finite direct sum of matrix traces, weight the corresponding vectors appropriately in a direct sum of tensor strategies. One must not replace an arbitrary admissible vector state by a trace: the construction of commuting right multiplication depends on traciality.

The converse tracial characterization of synchronous commuting correlations uses the equality of the two players' projections on the state vector. In a synchronous strategy the probabilities of different answers on the same question are zero, so for the projection $E_{x,a}$ of the first player and $F_{x,a}$ of the second,
\[
 \|(E_{x,a}-F_{x,a})\xi\|^2
 =\langle E_{x,a}\xi,\xi\rangle+\langle F_{x,a}\xi,\xi\rangle-2\langle E_{x,a}F_{x,a}\xi,\xi\rangle=0.
\]
Here the two marginals equal the matching probability by synchrony. Because all $E$ commute with all $F$, for every word $w(E)$ and any generator $E_i$,
$\langle E_iw(E)\xi,\xi\rangle=\langle w(E)\xi,F_i\xi\rangle=\langle w(E)E_i\xi,\xi\rangle$.
Cycling successive generators gives a trace on the generated operator algebra. A prohibited pair of zero probability has zero traced squared norm, so it vanishes in the tracial GNS quotient, where the trace is faithful. This explains the C*-algebraic formulation of the synchronous perfect-strategy problem without confusing it with plain existence of a projection model.

Dykema--Paulsen \cite{dp} establish equivalences relating the closure of finite synchronous correlations and Connes embedding. Slofstra's nonclosedness theorem \cite{slof} and the synchronous construction of Kim--Paulsen--Schafhauser \cite{slofsync} show the general danger of replacing exact finite strategies by limits; neither implies that a fixed finite presentation must be matrix-realizable. The MIP*=RE theorem of Ji--Natarajan--Vidick--Wright--Yuen \cite{mip} and the work of Goldbring--Hart \cite{gh} settle the failure of computability of the universal continuous theory of the hyperfinite factor and the negative Connes embedding conclusion. No theorem of that form automatically converts into undecidability of pure OML identities or exact fixed-dimensional systems of polynomial equalities.

A useful analytic question for the graph-of-algebras setting is therefore the following: given a compatible vertex trace family and prescribed cross-context joint moments, which graph structure makes the attainable trace set closed and which makes finite matrix realization dense? The finite-tree RFD theorem gives norm-separating exact *-representations, not necessarily convergence to an arbitrary chosen trace of the universal product. A faithful trace coming from a countable sum of matrix traces is available in the separable RFD case, but that is a selected trace rather than all traces. These distinctions are needed before importing quantum game results into order-preserving embedding theory.

\section{Amalgamation and representation}
Let $D\subset A,B$ be unital inclusions. The full amalgamated free product $A*_D B$ classifies compatible unital representations. Armstrong--Dykema--Exel--Li \cite{adel}, Proposition 2.2, show injectivity of the natural map under compatible enlargements of $A,B$ with the same amalgam $D$. Their Section 3 shows the danger of enlarging the amalgam itself. Their Theorem 4.2 states, for arbitrary finite-dimensional unital $A,B$ with the specified faithful unital embeddings of $D$, that the full amalgamated product is RFD exactly when faithful tracial states on the two algebras agree on $D$. This gives a norming supremum, not exact norm attainment in a fixed dimension.

For graph-indexed systems, one must specify a colimit rather than silently adding stable unitaries. In a tree, iterated full amalgamation gives the universal colimit. A maximal fundamental graph C*-algebra instead introduces edge unitaries and sets spanning-tree edge unitaries equal to one; on non-tree edges it enforces conjugacy, not literal coincidence (\cite{ff}, Section 3). These versions lead to distinct classification questions.

\begin{proposition}[Finite-tree criterion, elementary deduction]\label{p:tree}
Let $T$ be a finite tree, with finite-dimensional unital vertex algebras $A_v$ and edge algebras $D_e$ embedded unitally into both adjacent vertices. Its full amalgamated colimit $A_T$ is RFD iff there exist faithful tracial states $\tau_v$ agreeing on each edge.
\end{proposition}
\begin{proof}
The vertex inclusions are faithful by iterated two-factor amalgamation; every finite-dimensional vertex has finitely many simple summands. If $A_T$ is RFD, choose finitely many matrix representations whose sum is faithful on every vertex (one for each simple summand). Their direct sum normalized trace furnishes the required traces.

Conversely write $A_v=\bigoplus_j M_{d_{vj}}(\C)$. The trace of a minimal projection in a summand specifies a positive weight $t_{vj}$, and each restriction condition is an integer linear equation in all weights, using multiplicity matrices. A positive real solution has a positive rational solution: rational points are dense in the rational kernel. Clearing denominators supplies positive integer multiplicities $m_{vj}$, with identical restricted representation multiplicities on each edge. Connectedness gives a common total dimension $n=\sum_j d_{vj}m_{vj}$. Fix a representation $\pi$ of $A_T$ on $H$, a *-polynomial $f$ in the vertices and a unit vector $\xi$. Let $W\subset H$ be the complex span of $\xi$ and all intermediate word-evaluation vectors in $f\xi$. At each vertex, $K_v=\pi(A_v)W$ is finite-dimensional and invariant; its restricted representation has some integer multiplicities $k_{vj}$. Choose $N$ with $Nm_{vj}\ge k_{vj}$ for all $v,j$. Enlarge each $K_v$ by finite representations to a dimension-$Nn$ space $L_v$ with multiplicities $Nm_{vj}$. For an edge $e=uv$, the common subspace $K_e=\pi(D_e)W$ embeds in both $L_u,L_v$ with identical $D_e$ actions. Because the entire restricted representations have the same multiplicities, an edge intertwining unitary $L_u\to L_v$ fixing the specified copy of $K_e$ exists: decompose orthogonal complements into equal multiplicities after subtracting $K_e$. Use a rooted tree to identify all $L_v$ with $L_{root}$ using these unitaries. Each identification agrees on $W$, and compatible edge representations now yield a finite-dimensional representation $\rho$ of $A_T$ acting on every intermediate evaluation vector exactly as $\pi$ does. Consequently $\|\rho(f)\|\ge\|\pi(f)\xi\|$. As the universal norm is a supremum over $\pi,\xi$, matrix representations norm every *-polynomial, hence by norm density every element of $A_T$.
\end{proof}
In fact the proof gives a uniform bound for each fixed polynomial. If $L$ counts all intermediate word vectors including $\xi$, take $N=L\max_v\dim_{\C} A_v$, since each multiplicity in $K_v$ is at most $\dim K_v\le L\dim_{\C}A_v$ and all $m_{vj}\ge1$. Thus dimension $Nn$ suffices to norm $f$ exactly: it realizes arbitrarily close lower bounds at the same dimension, and the compatible matrix tuples form a compact set. This explicit bound does not address optimal growth.

This gives the literal tree criterion in the language of full unital C*-amalgamation. It generalizes the two-factor trace criterion by a direct witness argument and is not claimed to be new literature. In particular, no conjecture about the mere RFD property under these hypotheses is needed. It does not prove that projection lattice meets are preserved in arbitrary universal representations.
\section{Biduals, weak and strong events}
The bidual $A^{**}$ carries the canonical enveloping von Neumann algebra, but distinct representations may select different central summands. The support projection of a positive element in $A^{**}$ need not be in $A$. For example, $t\mapsto t$ in $C([0,1])$ vanishes at $0$; its support in the bidual is nontrivial since the point evaluation at $0$ annihilates it whereas evaluations at $t>0$ do not. A projection in $C([0,1])$ is constant. Thus a bidual projection cannot be assumed to be approximable in norm by internal projections. If $p,q$ are different projections and $q$ is central relative to $p$, their difference has norm one. Strong topology and norm topology must not be conflated.

Higuchi's Problem 8 comprehensive draft has a public record \cite{hig8}; the earlier Problem 8 work identifies finite-tree bidual path tests and shared interface unitary obstructions in the Problem 8 programme. These results motivate the bidual-mediator and cycle questions rather than transferring automatically to all C*-algebras. The precise hypotheses and conclusions of version 0.9 are discussed below. The separate Higuchi Hilbert equational theory work concerns lattice terms, not arbitrary C*-polynomial identities \cite{higE}.

\section{Amalgamation variants and effective decision boundaries}
The origin of the operator-algebraic event model is the passage from a collection of projectors to the associative algebra generated by their products. Gelfand--Naimark representation places every C*-algebra faithfully in bounded operators; it neither selects a Hilbert space dimension nor identifies a unique representation. In the commutative case Gelfand duality identifies unital C*-algebras with continuous functions on compact Hausdorff spaces; in the noncommutative case there is no analogous elementary spectrum classification. Finite-dimensional complex algebras are completely classified up to *-isomorphism by finite multisets of matrix sizes. For unital embeddings $\oplus_{\alpha}M_{n_\alpha}\hookrightarrow\oplus_\beta M_{m_\beta}$, a multiplicity matrix of nonnegative integers $k_{\beta\alpha}$ satisfies $\sum_\alpha k_{\beta\alpha}n_\alpha=m_\beta$; injectivity additionally requires every source summand to be represented. Two embeddings with equal multiplicities differ by a target unitary. This statement classifies each edge, not relative positions of several edges at the same vertex.

The full-versus-reduced distinction of Section 5.3 is crucial for a fixed tree of charts. The rational trace-matching proof of Armstrong--Dykema--Exel--Li and the matrix-factor case of Brown--Dykema, recalled in Sections 7.3 and 9, motivate the following effective criterion; reduced-norm approximation does not establish it.

For graph systems more general than a tree, Fima--Freslon \cite{ff}, Definition 3.2, use a maximal fundamental algebra generated by the vertex algebras and edge unitaries $u_e$. These satisfy $u_{\bar e}=u_e^*$, intertwine the two edge embeddings, and equal $1$ on a chosen maximal subtree. Example 3.4 identifies the tree special case with full amalgamated products. Their reduced construction has additional choices and Theorem 3.29 gives an inductive-limit description using reduced amalgams and HNN extensions. The existence of a conjugating unitary around a loop is not the demand that both copies agree literally. Thus neither these results nor RFD theorems for graph C*-algebras in the Cuntz--Krieger sense (e.g.\ \cite{bs}) settle the literal compatibility problem treated here.

For commutative separable factors over a common commutative subalgebra, Korchagin \cite{kor} establishes RFD of the full amalgamated product; the abelian hypothesis is substantive. Li--Shen \cite{ls} give results for RFD and MF amalgams under compatibility hypotheses; MF approximation uses matrix approximation rather than exact finite-dimensional representations. In general, exactness, nuclearity and RFD are different properties. These notions should not be identified: for example the universal algebra of two unrestricted unitaries is RFD by Choi's theorem but is not the commutative algebra of two scalar phases.

\subsection{Decision theory: a precise boundary from hypergraphs}
Given a finite hypergraph $H=(V,E)$, the unital universal projection algebra
\[
 C^*(H)=C^*\langle p_v=p_v^*=p_v^2,\ \sum_{v\in e}p_v=1\ (e\in E)\rangle
\]
uses only the self-adjoint projection symbols indexed by $V$. The defining relations imply pairwise orthogonality in each edge: if $p_i$ is a member of a partition, multiplication by $p_i$ on both sides gives $\sum_{j\ne i}p_i p_j p_i=0$, so every positive summand vanishes, and $p_jp_i=0$.

Fritz \cite{fritz}, Fact 9 and Lemma 10, recode finite binary linear-system quantum solutions in hypergraph projection representations. A binary variable is represented by a $\{\pm1\}$-valued observable, each parity constraint gives a PVM of the compatible joint outcomes, and marginal equalities identify the same observable across equations. Corollary 11 (the inverse sandwich conjecture) shows there is no algorithm deciding whether a finite hypergraph admits any nonzero quantum representation. Corollary 13 says infinitely many free hypergraph C*-algebras are not RFD. Theorem 14 gives undecidability of a universal implication between finite orthogonality/completeness premises and $0=1$ in complex Hilbert lattices. This is neither the pure identity problem of a fixed Hilbert lattice nor equality of two arbitrary C*-words with no hypotheses. Fritz \cite{fritz2} subsequently studies undecidability of RFD and other properties in this class. Thus a uniform decision or finite-dimensional witness theorem across all projection presentations would conflict with established theory. Restricting to literal finite trees and prescribed faithful compatible finite-dimensional vertices is a mathematically meaningful tractable subclass, not a rewording of the undecidable general problem.

\subsection{An effective consequence of the tree criterion}
For a finite tree whose vertex data and inclusion coefficients are exactly rational complex numbers (algebraic coefficients are equally suitable), the multiplicity matrix can be computed by determining the ranks in each summand; feasibility of positive rational weights is a finite rational linear-programming decision. Positivity may be replaced by inequalities $m_{vj}\ge1$ after common scaling, and a rational solution can be cleared to integer multiplicities. If necessary, a naive algorithm enumerates positive integer solutions after real feasibility has been established.

Consider a polynomial $f=\sum_\ell c_\ell a_{\ell,1}\cdots a_{\ell,l_\ell}$, where $a_{\ell,j}$ are vertex elements, and let $L=1+\sum_\ell l_\ell$. The explicit norm witness argument above produces a matrix size
\[
 D(f)=n L\max_v\dim_{\C}A_v .
\]
Every compatible representation of the universal full tree algebra has a dimension-$D(f)$ model witnessing $f$ to at least its norm on the chosen vector. There exists a compact parameter space for compatible matrix representations using fixed standard copies of each vertex irrep and conjugating unitaries subject to the edge equations. Therefore the supremum of matrix norms is attained at this size. For algebraic vertex data, inclusion maps, polynomial coefficients and vertex elements these variables and equations are semialgebraic in real and imaginary matrix entries; so is $\|\rho(f)\|\ge q$ for rational $q$: introduce a unit vector $\xi$ with $\|\rho(f)\xi\|^2\ge q^2$. By quantifier elimination for real closed fields, the exact norm is a computable real algebraic number. In particular polynomial word equality is decidable for this algebraic, trace-compatible, finite-tree input. All coefficients of $f$ and all vertex elements occurring in it must also be given by exact complex algebraic entries in the displayed finite-dimensional models; arbitrary real oracles do not yield this effective conclusion. This exact fixed-size conclusion is distinct from ordinary residual finite-dimensionality, which gives a norming supremum over all finite-dimensional representations. Fritz--Netzer--Thom \cite[Theorem 1.5 and Lemma 2.7]{fnt} obtain norm computability for finitely presented RFD groups and finite-dimensional norm attainment for elements of a free-group algebra, with a dimension bound. Courtney--Shulman \cite[Corollary 3.3 and Theorem 4.4]{cs} characterize RFD algebras by density of finite-dimensionally norm-attaining elements, and characterize when every element attains its norm in this way by finite-dimensionality of all irreducible representations. The tree result above guarantees exact attainment for the particular dense algebra of vertex polynomials, with an explicit bound depending on a positive integral solution of the edge restrictions. It neither asserts that every completed element attains its norm nor claims priority for finite-dimensional norm attainment itself.

More generally for finitely many nonzero polynomials $f_j$, use $L$ large enough for all their words in a direct sum representation with a finite family of designated vectors. The proof can preserve each of these witness trajectories in one finite carrier because the finite common subspace is the span of all the chosen intermediate vectors. Even if equality of operators $f_j=0$ is declared by a universal relation, that differs from forcing equality in a chosen finite-dimensional representation. In the latter case the finite-witness construction guarantees preservation of known zero values only on the tracked subspace, not identically on the enlarged carrier. This makes it inappropriate to apply the tree criterion to an arbitrary quotient by new global relations.

\section{Recent results on projection-context amalgamation}
The comprehensive Problem 8 v0.9 \cite{hig8} provides the relevant results in Sections 17--19. Theorem 17.1 is a fixed-model gluing theorem for two sub-OMPs: finite-dimensional shared generated boundary algebras, locally weak embeddings, preservation of all local sums, and compatibility of the marked boundary *-isomorphism are hypotheses. The exact additional condition is that any two private/source labels identified by their boundary images must already coincide as source elements. Infinite ampliation aligns boundary multiplicities; taking a direct sum over the boundary commutant forces the two faithful algebra images to intersect precisely in the boundary. Corollary 17.2 adds that finite ampliations of the two prescribed representations are possible exactly when their ordered boundary multiplicity vectors are proportional; the minimum common dimension is the least common multiple of their original dimensions. A single generic unitary in the finite commutant separates all finitely many distinct labels. This does not require every nonorder to be reflected.

Theorem 18.1 assumes a finite tree of nonzero unital complex vertex C*-algebras with faithful unital edge embeddings, without finite-dimensional restriction. The least dominating projection in the edge bidual is applied recursively along the unique path. Writing $\alpha_e,\beta_e$ for normal injections from the edge bidual into adjacent vertex biduals, define
\[
 R_0=P,\qquad d_j=\bigwedge\{d\in\mathcal P(D_{e_j}^{**}):R_{j-1}\le\alpha_j(d)\},\qquad R_j=\beta_j(d_j).
\]
The forced endpoint order in every faithful literal joint model is exactly $R_k\le Q$. The crucial mechanism is universal ampliation followed by independent choices of unitaries in the edge commutants. The closed span of the orbit is the least edge-bicommutant projection containing the given range, not simply a polynomial in edge generators. Lemma 18.2 supplies a joint model with faithful normal extensions on the vertex biduals, and Corollary 18.3 says that avoiding such chains for each prohibited order gives a single order-reflecting weak embedding by a direct sum of joint witnesses. The manuscript explicitly states that no finite-dimensional upper bound follows from the finite list of nonorders.

A one-edge example in Section 18.3 uses $D=C([0,1],M_2)$ with common marked projections generating $D$. At the two vertices $A_0=A_1=D\oplus M_2$ the shared embedding evaluates the extra summand at $t=0$ and $t=1$, respectively. The private projections $P=(0,I)$ and $Q=(1,0)$ are incomparable in the source OMP. A central spectral projection for the point $0$ in $D^{**}$ interpolates their images, forcing $P\le Q$. An interpolating $h\in\mathcal P(D)$ would have rank two at one endpoint and zero at the other, impossible by norm continuity. The example nevertheless admits a faithful weak model of the very same fixed algebras because weak injectivity is weaker than order reflection. This is the starting point of the bidual-detection question; it already demonstrates failure at path length one for a connected interface with nontrivial central bidual projections.

Theorem 19.1 passes to a simple cycle with the same literal boundary agreement: an amplified universal carrier at each vertex has transport set $\mathcal I(v,w)$ of unitaries intertwining its edge representations. For two arcs between $v,w$, permissible endpoint transports are the \emph{exact} intersection of their products, not intersections of closures. A joint model exists iff the common transport set is nonempty; every common transport is realized, so the corresponding endpoint order holds in all joint models iff it holds under every common transport. The finite square in Section 19.3 has two different rank-one projection contexts at its ends, each arc individually permitting a nonorder but both arcs jointly identifying a third projection because the two edge algebras generate $M_2$. Corollary 19.3 collects nonorder witnesses by direct sum while preserving all edges. This establishes the need for a coherent common edge variable, not simply independent applications of the one-cycle theorem.

\section{From cycle compatibility to separator transport}
The previous graph results treat paths and simple cycles. A general graph requires a single compatible family of chart identifications, not a list of independent cycle witnesses. The following expanded account is based on an unpublished supporting proof record \cite{frt012}, with prior-work boundary from \cite{hig8}. General variable elimination with induced-width control is standard (Dechter \cite{dechter}); the special feature here is the exact nonabelian relative-unitary relation and the preservation of prescribed cross nonorders. The proof is supplied because its output differs fundamentally from finite-dimensional norm bounds, both in the prescribed reference classes and in its treatment of infinite-dimensional unitary subsets.

\subsection{Representation data and transport sets}
Let \(\Gamma=(V,E)\) be a finite simple undirected graph. Let \(A_v\) be nonzero unital complex \(C^*\)-algebras, with edge algebras \(D_{uv}=D_{vu}\) and specified unital injective maps
\(\iota_{uv,u}:D_{uv}\to A_u\), \(\iota_{uv,v}:D_{uv}\to A_v\).
Fix faithful unital representations \(\rho_v:A_v\to B(H)\) on a common nonzero Hilbert space \(H\), and put \(G=\U(H)\).
References on separate Hilbert spaces of the same dimension can be identified by fixed unitaries.
Define
\[
 S_{uv}=\{t\in G:\rho_u(\iota_{uv,u}(d))
       =t\rho_v(\iota_{uv,v}(d))t^*
       \text{ for all }d\in D_{uv}\}.
 \tag{T.2.1}
\]
Thus \(S_{vu}=S_{uv}^{-1}\). In the Boolean-block case \(A_v\) is the finite-dimensional abelian algebra of block atoms and \(D_{uv}\) is either the scalar algebra or the algebra generated by the shared projection; checking the latter generator suffices. If \(S_{uv}\ne\varnothing\), it is a right coset \(t_0 C_v\), with \(C_v\) the subgroup of unitaries commuting with the represented \(v\)-side boundary. Subsequent products and intersections need not remain cosets.

A joint representation in the prescribed reference classes is exactly a tuple \(g=(g_v)_{v\in V}\in G^V\) satisfying
\[
 g_u^{-1}g_v\in S_{uv}\quad(uv\in E).
 \tag{T.2.2}
\]
Indeed, use \(a\mapsto g_v\rho_v(a)g_v^*\) at \(v\); cancellation gives (2.1), and conversely all prescribed-class models have this form. In a connected component common left multiplication of all gauges has no effect on the relative data. No compactness or finite-dimensionality of \(G\) is assumed.

For a prescribed cross nonorder \(P\not\le Q\), with \(P\in\Prj(A_u),Q\in\Prj(A_v)\), put
\[
 N_{uv}(P,Q)=\{t\in G:\rho_u(P)\not\le t\rho_v(Q)t^*\}.
 \tag{T.2.3}
\]
The additional constraint is exactly \(g_u^{-1}g_v\in N_{uv}(P,Q)\). Nonorders within one local algebra are already preserved by faithfulness. Nonorders across disconnected components are queried in exactly the same way; relative gauges there are initially unconstrained.

\subsection{The width-two transfer theorem}
A tree decomposition has bags \(B_i\subseteq V\), arranged in a tree, covering all vertices and edges, such that the bags containing any vertex form a connected subtree. Its width is \(\max_i |B_i|-1\).
\begin{lemma}[Fill-in elimination]
If a finite graph has treewidth at most \(k\), it has an ordering in which each deleted vertex has at most \(k\) remaining neighbors after preceding steps have filled in all pairs of remaining neighbors of their deleted vertices. Any vertices in a designated bag can be left until last.
\end{lemma}
\begin{proof}
Root a width-\(k\) tree decomposition at the designated bag, or any bag if none is designated. At a nonroot leaf with bag \(B\) and parent bag \(B'\), remove the leaf if \(B\subseteq B'\). Otherwise take \(x\in B\setminus B'\). Running intersection implies \(x\) occurs nowhere else in the current decomposition. Every current neighbor of \(x\) therefore belongs to \(B\); there are at most \(k\) such neighbors. Fill-in edges between them remain covered by \(B\); remove \(x\) from the bag and repeat. The smaller decomposition still covers all undeleted vertices and edges and preserves running intersection. Finish in the root bag, postponing any designated vertices there. All operations terminate since their number is bounded by deletions of vertices and bags.
\end{proof}

\begin{theorem}[Exact nonabelian transfer]\label{thm:base}
For \(\tw(\Gamma)\le2\), feasibility of (2.2) is equivalent to successful completion of the following procedure along a width-two fill-in ordering. Store oriented sets and their inverses; a new unconstrained pair has set \(G\).
\begin{enumerate}
\item An isolated vertex may be removed.
\item At a vertex \(v\) with one remaining neighbor \(a\), require \(S_{av}\ne\varnothing\) and remove \(v\).
\item At a vertex \(v\) with two remaining neighbors \(a,b\), replace
\[
 S_{ab}\ \longleftarrow\ S_{ab}\cap(S_{av}S_{vb}),\qquad
 S_{ba}\ \longleftarrow\ S_{ab}^{-1},
 \tag{T.3.1}
\]
require the updated set to be nonempty, and remove \(v\) and its incident constraints. Here \(AB=\{ab:a\in A,b\in B\}\), in the indicated order, with no closure operation.
\end{enumerate}
An initially empty edge fails. At each step the remaining solution set is precisely the coordinate projection of the preceding exact solution set. Every final surviving assignment lifts to a full solution.
\end{theorem}
\begin{proof}
An isolated vertex admits an arbitrary gauge; a vertex with one neighbor can be restored by \(g_v=g_a t\), \(t\in S_{av}\). At degree two, every solution gives
\(g_a^{-1}g_b=(g_a^{-1}g_v)(g_v^{-1}g_b)\in S_{av}S_{vb}\), and also lies in any preceding \(S_{ab}\). Conversely if the remaining gauges satisfy the updated relation, choose an exact factorization \(g_a^{-1}g_b=tu\) with \(t\in S_{av},u\in S_{vb}\). Set \(g_v=g_a t\); then \(g_v^{-1}g_b=u\). All other constraints are unchanged. This proves the projection equality and lifting at each step, and induction gives the result. An empty intermediate relation forbids all solutions.
\end{proof}

The procedure performs at most \(|V|\) vertex deletions, at most \(|V|\) set products and intersections of type (3.1), and only checks of the stored relations for emptiness (up to a constant number per deletion plus the initial edges). No step needs a list of simple cycles. The width bound depends neither on the cycle rank nor the lengths of the cycles. This count treats exact set operations as primitives, not as unit-cost computable operations on arbitrary subsets of an infinite-dimensional unitary group.

For a tree all edge sets nonempty implies feasibility, since one-neighbor elimination never creates a constraint. If two endpoints are kept, their unique path transfers by the ordered product of its edge sets; all off-path branches can be discarded. On a single simple cycle keep two distinct vertices \(u,v\), reduce each arc in its directed \(u\)-to-\(v\) order, and intersect their two products. This is precisely the two-arc endpoint transport result of \cite[Theorem 19.1]{hig8}, with reversed orientation relative to its transport \(h_v^*h_u\). Thus the tree and one-cycle tests are recovered as exact sets, not merely feasibility.

Under a change \(\rho'_v=k_v\rho_v(\cdot)k_v^*\) of reference coordinates, \(S'_{uv}=k_uS_{uv}k_v^{-1}\); (3.1) transforms by the same rule. Changing the direction in a transfer reverses product order and takes inverses, so feasibility is unchanged. Independence of permissible elimination order for a specified projected solution set follows from the projection equality in Theorem~\ref{thm:base}. This gives a coordinate- and elimination-order invariant obstruction.

\subsection{Endpoint projections and all nonorders}
For distinct \(u,v\), the exact transport set of the \emph{whole graph} is
\[
 T_{uv}=\{g_u^{-1}g_v:g\text{ satisfies all constraints (2.2)}\}.
 \tag{T.4.1}
\]
It cannot in general be obtained by considering two paths and discarding all other paths. The following bounded-width projection procedure computes it even if \(uv\) is initially a nonedge.

\begin{lemma}[General separator projection]\label{lem:sep}
For constraints on tuples of group variables, each invariant under common left multiplication, eliminate \(x\) by collecting every current relation containing \(x\), enforcing them jointly, and projecting out \(g_x\). Leave the other relations unchanged. The projected relation has the scope of the remaining neighbors of \(x\) in the filled interaction graph. If \(x\) has at most \(k\) such neighbors, the new relation involves at most \(k-1\) relative group coordinates if that scope is nonempty. An empty scope records a feasibility bit. Every feasible residual assignment lifts.
\end{lemma}
\begin{proof}
Let \(W\) be the union of the scopes of the collected relations, with \(x\in W\). For a tuple on \(W\setminus\{x\}\), include it in the new relation precisely if one common \(g_x\in G\) satisfies every collected relation, all evaluated on its restriction to the respective scope. This is a finite intersection after lifting the relations to \(W\), followed by one existential projection. It is not an intersection of separately projected relations. The definition proves exact solution-set projection and lifting in both directions. The new relation inherits common-left invariance. If \(W\setminus\{x\}\ne\varnothing\), choose an anchor \(a\) in that set: normalize by multiply\-ing by \(g_a^{-1}\), so the relation is stored using only coordinates \(g_a^{-1}g_b\) for the other survivors, with one free group element \(g_a^{-1}g_x\) in the existential projection. Scopes are cliques in the filled interaction graph by induction. The claimed width follows.
\end{proof}

\begin{theorem}[Width-three endpoint query]\label{thm:query}
If the base graph has treewidth at most two, every exact set \(T_{uv}\) is computable as a finite separator-set expression using at most \(|V|-2\) eliminations with at most three current neighbors of each eliminated vertex. Each stored nonempty-scope separator relation uses at most two relative group coordinates. Every element of the resulting endpoint set is realized by an actual full-graph tuple of gauges.
\end{theorem}
\begin{proof}
In any width-two tree decomposition take a bag containing \(u\) and a bag containing \(v\), and add \(u\) to every bag along the connecting tree path. Running intersection remains true for \(u\), unchanged for others; the enlarged bags have size at most four. The last bag now contains \(u,v\). This is a width-three decomposition of the graph with an added unconstrained edge \(uv\). Root it at that bag. The fill-in lemma allows \(u,v\) to be left until all other vertices have been eliminated. Apply Lemma~\ref{lem:sep} with \(k=3\), including the unconstrained edge (which excludes no assignments). Intersect all residual relations on the pair, and test the scalar bits. Normalize \(g_u=1\); the possible values of \(g_v\) are precisely (4.1), by exact projection and constructive lifting.
\end{proof}

In particular, for feasible base data an order \(P\le Q\) between different local charts is forced in every prescribed-class model if and only if
\[
 T_{uv}\cap N_{uv}(P,Q)=\varnothing.
 \tag{T.4.2}
\]
Feasibility is checked separately, so this is not vacuous universal truth.

\paragraph{Arbitrary fixed references, simultaneous nonorders.}
For a finite collection \(\mathcal N\) of ordered nonorders, add the sets (2.3) as binary constraints, intersecting all constraints assigned to the same oriented pair and taking inverses on the reverse pair. Lemma~\ref{lem:sep} now gives the \emph{exact simultaneous} criterion, without stability or dimension assumptions. Given \(m=|\mathcal N|\), one can bound the augmented graph width by \(2+m\): choose one endpoint of each additional pair and add all chosen vertices to every original bag. Every comparison edge is then covered, and the running intersection condition holds. Thus the procedure takes at most \(|V|\) eliminations with a separator width controlled by the base width and comparison data, not by the number of base cycles. For fixed finite matrices over the real algebraic numbers (real and imaginary parts), feasibility of the finite system is decidable in principle by real closed field quantifier elimination: unitarity and edge constraints are polynomial equalities, and \(P\not\le tQt^*\) is the strict inequality that the squared Frobenius norm of \((1-tQt^*)P\) is positive. This last observation is not an effective assertion for arbitrary infinite-dimensional or noncomputably presented groups.

\paragraph{Fixed stable references.}
Call \(\rho_v\) stable here if every nonempty finite direct sum of copies is unitarily equivalent to \(\rho_v\). In this regime the width-three queries alone suffice for all nonorders.

\begin{theorem}[Complete stable transport obstruction]\label{thm:complete}
For a finite graph of treewidth at most two and fixed stable references, define the obstruction
\[
 \Omega=\left(\ind_{\text{base procedure fails}},\
  \big(\ind_{T_{uv}\cap N_{uv}(P,Q)=\varnothing}\big)_
                 {(u,P;v,Q)\in\mathcal N}\right),
 \tag{T.4.3}
\]
where internal nonorders have already been checked locally. Every bit is determined by the separator procedures above. A joint model in the prescribed reference classes preserving all these nonorders exists if and only if \(\Omega=0\).
\end{theorem}
\begin{proof}
A joint model supplies a feasible tuple and one element in each nonempty intersection. For sufficiency use Theorem~\ref{thm:query} to reconstruct one full-graph model for each specified cross nonorder, in which that nonorder holds. If there are none, use one base model. Form their finite orthogonal Hilbert direct sum, using the direct sum of the local representations at every vertex. This is faithful and unital, and all edge identifications persist. Projection comparisons in a direct sum hold if and only if they hold in every summand, so each specified nonorder survives in its own summand. By stability each local direct-sum representation belongs to the original reference equivalence class; a common Hilbert-space identification of the finite direct sum with \(H\) preserves this fact and all comparisons. Thus the model is as prescribed.
\end{proof}

Every bit in (4.3) is invariant under reference-coordinate changes: in particular \(T'_{uv}=k_u T_{uv}k_v^{-1}\), and the same transformation holds for \(N\). The exact projection theorem also makes the bits independent of elimination choices. The number of eliminations is at most \(|V|(1+m)\) for \(m\) queries; width never exceeds three. This assertion is strictly stronger than independence of simple-cycle feasibility tests; it retains the full correlated choices on separators. For arbitrary nonstable references the simultaneous criterion is instead the preceding augmented-graph procedure, since finite direct sums can change the specified reference classes.

\subsection{Why stable references lose no faithful models}
We include the full cardinal-amplification argument, since it is essential that changing the references in this manner does not erase fixed local algebra relations or any projection nonorders. This is the graph-independent extension of the saturation argument in \cite[Lemma 19.2]{hig8}, not a new claim of novelty for saturation itself.

\begin{lemma}[Common faithful normalization]\label{lem:stable}
Let \(\theta=\max(\aleph_0,\max_v|A_v|)\) and \(\kappa=2^\theta\).
For each \(A_v\), fix the direct sum \(\sigma_v\) of \(\kappa\) copies of the cyclic GNS representation of each state of \(A_v\). Its Hilbert dimension is \(\kappa\), it is faithful, and it is stable. Each pair of restrictions of the \(\sigma_v\)'s to a shared unital embedded \(D_{uv}\) is unitarily equivalent. Moreover every faithful joint representation of the specified \(A_v\)'s on an arbitrary Hilbert space can be replaced by one in these fixed \(\sigma_v\) classes, with exactly the same labeled projection orders and nonorders and the same algebraic relations.
\end{lemma}
\begin{proof}
A nonzero unital \(C^*\)-algebra has a state, and states distinguish positive nonzero elements. The GNS sum is therefore faithful. The state space of each \(A_v\) has cardinal at most \(\kappa\) and every cyclic GNS Hilbert space has dimension at most \(\theta\). The multiplicity \(\kappa\) gives dimension exactly \(\kappa\). Multiplying by a finite positive integer leaves its multiplicity unchanged, giving stability.

Given a faithful joint model \((\pi_v)\), put \(C=C^*(\bigcup_v\pi_v(A_v))\), unital on its original nonzero Hilbert space. A rational complex \(*\)-algebra generated by the finite union of images is norm-dense in \(C\) with cardinal at most \(\theta\). Continuity bounds the number of states by \(\kappa\), and the images of this dense algebra are dense in any cyclic GNS space (dimension at most \(\theta\)). Consequently the \(\kappa\)-amplified universal GNS representation \(\lambda\) of \(C\) is faithful and has dimension \(\kappa\). The new maps \(\lambda\pi_v\) respect all edge equalities and all algebraic relations. In particular \(P\le Q\) for projections in \(C\) is equivalent to \((1-Q)P=0\). Faithfulness of \(\lambda\) preserves and reflects this condition, including nonzero failures.

We verify the precise reference classes. By the state extension theorem for unital inclusions of \(C^*\)-algebras, every state of \(\pi_v(A_v)\) extends to a state of \(C\). For each state of \(A_v\) and each of its \(\kappa\) repetitions, select a separate summand of \(\lambda\) realizing one such extension. This allocation is possible: there are at most \(\kappa\) pairs, and each chosen extension has \(\kappa\) separate copies available. In that GNS summand take the closed cyclic subspace for \(\pi_v(A_v)\) generated by the state vector. It is reducing for the represented \(A_v\), since the algebra is \(*\)-closed, and its cyclic representation is the GNS representation of the chosen state of \(A_v\). The direct sum of these reducing subspaces contains a reducing copy of \(\sigma_v\). Conversely a unital representation on a Hilbert space of dimension \(\kappa\) decomposes as an orthogonal sum of at most \(\kappa\) cyclic subrepresentations: use a maximal family of mutually orthogonal reducing cyclic subspaces; any nonzero orthogonal remainder contains another such subspace. Normalize the cyclic vectors to obtain states. Thus \(\lambda\pi_v\) admits a reducing intertwining isometry into \(\sigma_v\).

For completeness, mutual reducing isometries imply unitary equivalence. Write them \(V:H_1\to H_2\) and \(W:H_2\to H_1\). Let \(L=H_1\ominus WH_2\), and let \(H_0=\bigoplus_{n\ge0}(WV)^nL\). These subspaces are mutually orthogonal (the image of \(WV\) is within \(WH_2\)), reducing, and \(WVH_0=H_0\ominus L\). On \(H_0\) use \(V\); on \(H_0^\perp\subseteq WH_2\) use \(W^*\). After applying \(W\) the two images are \(H_0\ominus L\) and \(H_0^\perp\); these are orthogonal and span \(WH_2\). The resulting operator is therefore a surjective isometric intertwiner. Apply this to the two reducing copies above. It follows that \(\lambda\pi_v\) is unitarily equivalent to \(\sigma_v\). Identifying all these Hilbert spaces of dimension \(\kappa\) with one fixed space proves the required reference-model statement.

Exactly the same state-extension and mutual-reducing-copy argument applies to \(D_{uv}\subseteq A_v\) and the restriction of \(\sigma_v\), whose dimension is \(\kappa\). Both endpoint restrictions are equivalent to the \(\kappa\)-amplified universal representation of \(D_{uv}\), even if there is no global joint model.
\end{proof}

The lemma is not an assertion that a separately prescribed finite-dimensional representation can be amplified while retaining its original finite dimension. It is a normalization for existence across all faithful representations of the fixed algebras and inclusions. If dimension or multiplicity is part of the data, use its actual prescribed-reference criterion instead.

\begin{corollary}[OMP block gluing]
Let a finite OMP be covered by fixed locally order-reflecting representations of its Boolean blocks (or induced pieces with specified faithful local algebras). Assume occurrences of each label form a connected subgraph with prescribed edge agreement, and every required orthogonal sum with its summands and value lies in a local piece. For treewidth at most two, use the fixed stable references of Lemma~\ref{lem:stable} and choose as \(\mathcal N\) all cross nonorders of the source. The existence of an order-reflecting weak representation preserving the specified algebras is equivalent to vanishing of (4.3).
\end{corollary}
\begin{proof}
Connected occurrence and edge agreement define a unique projection for each label. The required complements, bounds and orthogonal sums hold in their pieces by faithfulness and the prescribed local maps. Every source order is preserved since \(a\le b\) in an OMP implies \(b=a\oplus(b\wedge a')\). Theorem~\ref{thm:complete} gives the cross nonorders and local faithfulness gives internal ones, hence order reflection and injectivity. The converse uses Lemma~\ref{lem:stable} followed by necessity in Theorem~\ref{thm:complete}. No preservation of arbitrary lattice meets or joins is asserted; the problem is weak OMP representation, not strong OML embedding.
\end{proof}

For such universal references every individual edge is compatible. Hence on a tree the transport-feasibility bit vanishes. Cross nonorders may nevertheless be forced to fail, as in \cite[Theorem 18.1]{hig8}; these are the separate comparison bits. This distinction is required for the distinction between compatible algebra gluing and order reflection.

\subsection{Failure of independent simple-cycle tests}
We now show, by fixed faithful Boolean block data, that a test which checks feasibility and all nonorders around each simple cycle separately can give a false positive. The \emph{complete} separator test does not have this defect.

\subsubsection{The source diagram and fixed chart ranks}
Use seven vertices \(A,B,C_1,C_2,D_1,D_2,D_3\) with three internally disjoint \(A\)-to-\(B\) paths: the edge \(AB\), the length-three path through \(C_1,C_2\), and the length-four path through \(D_1,D_2,D_3\). The Boolean blocks of three atoms each are
\[
\begin{array}{c|c@{\qquad}c|c}
 A&p,a,d & B&p,b,e\\
 C_1&a,c,x_1&C_2&c,b,x_2\\
 D_1&d,f,y_1&D_2&f,g,y_2\\
 D_3&g,e,y_3&&
\end{array}
\tag{T.6.1}
\]
Shared atoms are exactly the edge labels. There are eight edges and seven vertices, so the graph is connected of cycle rank two. A width-two tree decomposition has central bag \(\{A,B\}\), one outward chain \(\{A,C_2,B\},\{A,C_1,C_2\}\), and the other outward chain \(\{A,D_3,B\},\{A,D_2,D_3\},\{A,D_1,D_2\}\). It covers the three paths and satisfies running intersection.

Here is an explicit verification that this is a genuine OMP rather than an inconsistent block scheme. Take all zero-one assignments to the thirteen atom names selecting exactly one atom in each block. There are fifteen:
\[
\begin{array}{lll}
 px_1x_2y_1y_2y_3 & gpx_1x_2y_1 & fpx_1x_2y_3\\
 dex_1x_2y_2 & cpy_1y_2y_3 & cgpy_1\\
 cfpy_3 & cdey_2 & bdx_1y_2y_3\\
 bdgx_1 & aex_2y_1y_2 & aefx_2\\
 aby_1y_2y_3 & abgy_1 & abfy_3
\end{array}
\tag{T.6.2}
\]
Each displayed string lists the atoms assigned one. Interpret each atom by its truth set on these assignments, and its coatom by the complement. The exact finite certificate \texttt{check\_theta.py} enumerates all \(2^{13}\) assignments, validates (6.1), then checks all \(4\cdot13^2=676\) ordered signed atom comparisons. More explicitly, for \(a,b\) names and signs \(s,t\in\{0,1\}\), inclusion holds exactly if
\[
 (a=b\ \&\ s=t)\quad\text{or}\quad
 (a\ne b\ \&\ s=0\ \&\ t=1\ \&\ a,b
                  \text{ belong to a common block}).
 \tag{T.6.3}
\]
All labels are nonzero proper subsets as witnessed in (6.2). The family of signed sets together with the empty and full sets is closed under complement and orthogonal finite sums: distinct orthogonal atoms occur in one block and their union is the third atom's complement; an atom is orthogonal to a coatom only when complementary; there are no distinct orthogonal coatoms. This is an OMP under the inherited order, orthocomplement and orthogonal sums (if \(X\subseteq Y\), then the ambient difference is the complement of the orthogonal sum \(X\cup Y'\), which also belongs to the family). Each triple of mutually orthogonal atoms is a listed block: an orthogonal pair lies in a unique listed triple, and any third atom orthogonal to both must lie below the third member of that triple, which forces equality. No additional maximal two-atom block occurs since every atom belongs to a listed triple. Thus these are its Boolean blocks and all nontrivial intersections are the claimed four-element Boolean interfaces. This truth-set model also gives an unrestricted faithful Hilbert representation by diagonal projections on fifteen dimensions.

Fix instead dimension sixteen and the following strictly positive ranks for the local faithful Boolean chart representations:
\[
\begin{array}{c|rrrrrrrrrrrrr}
 \text{label}&p&a&b&c&d&e&f&g&x_1&x_2&y_1&y_2&y_3\\ \hline
 \rank&4&6&6&8&6&6&7&6&2&2&3&3&4
\end{array}
\tag{T.6.4}
\]
All three ranks in any block sum to sixteen. A unital faithful representation of a three-atom Boolean algebra in sixteen dimensions is determined up to unitary equivalence by the three atom ranks. Thus any chosen reference PVMs of these ranks have nonempty individual edge transport sets, and any local PVM model of these same ranks is in the prescribed chart class.

\begin{proposition}[Two-path incompatibility]\label{prop:theta}
There is no full joint model of (6.1) with ranks (6.4), over either the real or complex field. The same holds if all ranks and ambient dimension are multiplied by the same positive integer.
\end{proposition}
\begin{proof}
Write the labels as subspaces. Inside the twelve-dimensional \(p'\), \(d\) is the orthogonal complement of \(a\), and \(e\) the orthogonal complement of \(b\). Let \(t=\dim(a\cap b)\). Finite-dimensional dimension formulas give
\(\dim(d\cap e)=12-\dim(a+b)=t\).
The space \(c\), of dimension eight, is orthogonal to both \(a\) and \(b\). Hence \(8\le16-(12-t)=4+t\), i.e. \(t\ge4\). The spaces \(f,g\), of ranks seven and six, respectively are orthogonal to \(d,e\) respectively, and to one another. Both are therefore orthogonal to \(d\cap e\), giving \(13\le16-t\), i.e. \(t\le3\), a contradiction. After scaling by any positive integer \(k\), exactly the same calculation gives \(t\ge4k\) and \(t\le3k\).
\end{proof}

\subsubsection{All simple cycles separately pass, including the outer cycle}
The following explicit real rational matrices establish the positive side of each cycle test, in the same chart reference classes (6.4). They also preserve all distinct-label nonorders in that cycle's diagram; thus the obstruction is not an artifact of missing comparisons along one arc.

Let \(e_0,\ldots,e_{15}\) be the standard orthonormal basis. Denote the orthogonal projection onto the span of vectors \(v_1,\ldots,v_k\) by \([v_1,\ldots,v_k]\) and abbreviate \([i,j)=[e_i,\ldots,e_{j-1}]\). In the next formulas lower-case names denote projection matrices; subtraction from \(I\) is ordinary matrix subtraction.

\paragraph{Cycle through \(AB,C_1,C_2\).}
Set
\[
\begin{split}
 p&=[0,4),\quad a=[4,10),\quad b=[4,9)+[e_{10}],\\
 d&=I-p-a,\quad e=I-p-b,\quad
 c=p+[11,16)-[e_0+e_{11}],\\
 x_1&=I-a-c,\qquad x_2=I-b-c.
\end{split}
\tag{T.6.5}
\]
The four blocks of this cycle are \(A,B,C_1,C_2\); \(d,e,x_1,x_2\) are private in the cycle.

\paragraph{Cycle through \(AB,D_1,D_2,D_3\).}
Set
\[
 p=[0,4),\ a=[e_4]+[5,10),\ b=[e_4]+[10,15),\
 d=I-p-a,\ e=I-p-b.
\tag{T.6.6}
\]
For the next two constructions, define \(z_0,\ldots,z_4\) as the columns of the exact orthogonal Householder matrix
\(I_5-2vv^T/(v^Tv)\), \(v=(1,2,3,4,5)^T\), inserted into the first five coordinates of the sixteen-dimensional space. Let \(F=[z_0,z_1,z_2]\), \(G_0=[z_3,z_4]\). Put
\[
\begin{split}
 \ell_f&=\sum_{i=0}^4(i+1)e_{5+i}+z_0+2z_1+3z_2,\\
 \ell_g&=2e_{10}+3e_{11}+5e_{12}+7e_{13}+11e_{14}+z_3+2z_4,\\
 f&=[5,10)+F-[\ell_f],\qquad g=[10,15)+G_0-[\ell_g],\\
 y_1&=I-d-f,\qquad y_2=I-f-g,\qquad y_3=I-g-e.
\end{split}
\tag{T.6.7}
\]
The cycle contains \(A,B,D_1,D_2,D_3\).

\paragraph{Outer seven-edge cycle.}
Here the deleted edge \(AB\) is not imposed, so its two local labels \(p_A,p_B\) are distinct private copies. The corresponding cycle test involves the same seven local algebras but only the seven outer edge constraints. Define
\[
\begin{split}
 v_a &=(3e_6+4e_4)/5,\quad v_b=(3e_{11}+4e_4)/5,\\
 a&=[0,4)+[e_5,v_a],\quad b=[0,4)+[e_{10},v_b],\\
 d&=[10,16),\quad e=[5,10)+[e_{15}],\\
 p_A&=I-a-d,\qquad p_B=I-b-e,\\
 c&=I-[e_0,e_1,e_2,e_3,e_5,e_{10},v_a,v_b].
\end{split}
\tag{T.6.8}
\]
Use the same \(f,g,y_1,y_2,y_3\) formulas (6.7), and \(x_1=I-a-c,\ x_2=I-b-c\).
The only unsatisfied original boundary identification is deliberately omitted from this cycle test. Imposing it would no longer be an independent test of the outer cycle, but of the full graph.

\paragraph{Exact certificate and verification coverage.}
The supplementary exact verifier \texttt{check\_theta.py} constructs (6.5)--(6.8) with rational arithmetic. For independent listed column vectors the implementation of the span projection is \(B(B^TB)^{-1}B^T\), so it works entirely over the rationals. It checks each matrix is symmetric idempotent with the declared trace, checks mutual orthogonality of each listed PVM and that its sum is \(I\). For signed matrices \(P_0,Q_0\) (atom/complement), inclusion is exactly \(Q_0P_0=P_0\). The program compares this equation with (6.3) on \emph{all} ordered signed pairs, not merely specified intersections, for the corresponding cycle's block list. Zero and unit comparisons follow because all nontrivial projections have positive rank strictly less than sixteen, including their complements.
\[
\begin{array}{lrrr}
\toprule
\text{cycle}&\text{atom labels}&\text{signed comparisons}&\text{mismatches}\\
\midrule
AB\text{ and }C_1,C_2&8&256&0\\
AB\text{ and }D_1,D_2,D_3&10&400&0\\
\text{outer with }p_A,p_B&14&784&0\\
\midrule
\text{total}&&1440&0\\
\bottomrule
\end{array}
\]
These assertions are exact rational equality tests. The script also verifies the separate fifteen-state truth-set certificate of the source. The full contradiction is by rank, not by a failed numerical optimizer. The example has the smallest possible cycle rank for a failure comparing two independently compatible sets of cycle conditions (a tree or one simple cycle cannot exhibit this multi-cycle defect). We do \emph{not} claim a minimum number of Boolean blocks or atoms. The separator invariant is complete. The theta example demonstrates why the weaker independent-cycle tests must be replaced.

The preceding proofs supply exact set expressions and lifting maps. In particular they do not assume that arbitrary infinite-dimensional unitary sets have effective finite descriptions. Under algebraic fixed finite matrix data the expressions are semialgebraic; when the scale is unbounded the realizability question remains separate. The theta example is a fixed-ratio negative result at every scale, not a counterexample to the existence of all faithful models: the different-ratio Boolean truth-set model is explicit. Earlier path- and two-arc results \cite[Theorems 18.1 and 19.1]{hig8} are recovered in their original scope. This is an extension of the precise transport framework, not a claim that the general constraint-elimination principle is new.

\section{Projection profiles, ideal support and exact mediation}
The one-edge connected-interface example of \cite[Section 18.3]{hig8} established that an ordinary boundary projection cannot always mediate a forced order. It does not by itself answer whether knowing \emph{all} such boundary projection comparisons determines that forced order. The following account draws on the unpublished proof record \cite{frt015}. It compares pairs of diagrams with the same marked local comparisons but different concrete boundary embeddings, and then classifies the defect for the quotient-diagonal family. The ideal property is classical \cite{PP}; we use projection-generated subideals to isolate exactly what projection profiles lose. No priority is asserted for the already-published one-edge example or the ideal operation itself.

\subsection{Exact one-edge classification for arbitrary quotients}
Let $D$ be a nonzero unital $C^*$-algebra, and let $I,J$ be proper closed two-sided ideals (zero is allowed). Write $q_I:D\to D/I$ and $q_J:D\to D/J$. Define the vertex algebras and boundary maps
\[
 A_I=D\oplus D/I,\quad A_J=D\oplus D/J,\qquad
 j_I(d)=(d,q_I(d)),\quad j_J(d)=(d,q_J(d)).
\]
The maps are unital and injective. The private marks are
\[
 p_I=(0,1_{D/I}),\quad p'_I=(1_D,0),\qquad
 p_J=(0,1_{D/J}),\quad p'_J=(1_D,0).
\]
These are nonzero proper central projections in the respective vertices. The tested order is $p_I\le p'_J$.

The normal quotient maps on biduals have weak-* closed two-sided ideal kernels, so for central projections $z_I,z_J\in D^{**}$,
\begin{equation}
 \ker q_I^{**}=D^{**}(1-z_I),\qquad
 \ker q_J^{**}=D^{**}(1-z_J).
 \label{eq:support}
\end{equation}
Indeed $q_I^*$ identifies $(D/I)^*$ with the annihilator of $I$ in $D^*$, so the kernel of $q_I^{**}$ is the weak-* closure $I^{\perp\perp}$ of $I$; every weak-* closed two-sided ideal in a von Neumann algebra is central projection generated. This also identifies $z_ID^{**}$ normally with $(D/I)^{**}$. The sum $I+J$ is closed: it is the preimage under $q_I$ of the $C^*$-algebra image $q_I(J)$, which is closed. The weak-* closed ideal generated by $I+J$ equals the sum of their central ideals in \eqref{eq:support} (this sum is weak-* closed, and both summands are the closures of the respective ideals). Thus
\begin{equation}
 z_{I+J}=z_Iz_J
 \label{eq:supportsum}
\end{equation}
with support $0$ for $I+J=D$.

\begin{theorem}[Forced order and mediators]\label{thm:forced}
For all such $I,J$ the following are equivalent:
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item $p_I\le p'_J$ in every faithful joint model.
\item $I+J=D$.
\item $z_Iz_J=0$.
\item There exists $e\in\Proj(D^{**})$ with $p_I\le j_I^{**}(e)$ and $j_J^{**}(e)\le p'_J$.
\end{enumerate}
The set of all mediators consists exactly of the projections in $[z_I,1-z_J]$. A mediator in $D$ exists exactly when some $h\in\Proj(D)$ satisfies $1-h\in I$ and $h\in J$.
\end{theorem}
\begin{proof}
By normality $j_I^{**}(e)=(e,q_I^{**}(e))$ in the bidual direct sum. The two comparisons in (iv) are respectively $q_I^{**}(e)=1$ and $q_J^{**}(e)=0$, which by \eqref{eq:support} mean $z_I\le e\le1-z_J$. Thus (iii) and (iv) are equivalent, $z_I$ is the least mediator, and \eqref{eq:supportsum} gives (ii)$\Leftrightarrow$(iii). For $h\in\Proj(D)$ the same tests read $1-h\in I,h\in J$. A joint model's extensions agree on $D^{**}$ by normality and weak-* density of $D$. Applying them to the mediator proves (iv)$\Rightarrow$(i).

For nonvacuity and the converse, let $\rho_D,\rho_I,\rho_J$ be faithful unital Hilbert representations of the respective algebras $D,D/I,D/J$. On the direct sum of their Hilbert spaces define
\begin{align*}
 \pi_I(d,a)&=\rho_D(d)\oplus\rho_I(a)\oplus\rho_J(q_J(d)),\\
 \pi_J(d,b)&=\rho_D(d)\oplus\rho_I(q_I(d))\oplus\rho_J(b).
\end{align*}
These are faithful and agree on $D$. If $I+J\ne D$, represent its nonzero quotient unitally on a Hilbert space. The quotient maps from $D/I,D/J$ to this quotient define representations of $A_I,A_J$ via their second coordinates which agree on $D$, but make $p_I=1$ and $p'_J=0$. Their direct sum with the faithful base gives a faithful joint model failing the order. Hence (i)$\Rightarrow$(ii).
\end{proof}

\subsection{Exactly what all boundary projection tests determine}
For each $h\in\Proj(D)$ the full directional comparisons with private signs are
\begin{equation}
\begin{array}{c|c}
\text{test}&\text{necessary and sufficient condition}\\ \hline
 j_I(h)\le p_I& h=0\\
 p_I\le j_I(h)& 1-h\in I\\
 j_I(h)\le p'_I& h\in I\\
 p'_I\le j_I(h)& h=1.
\end{array}
\label{eq:tests}
\end{equation}
Each follows by the two coordinates. The same table holds for $J$. Boundary-to-boundary comparisons are exactly those in $D$, and private comparisons within one vertex are exactly those in a four-element Boolean algebra. Bounds are included; complements make equality and orthogonality tests consequences of the listed comparisons. Thus the full named profile against every $D$-projection records precisely
\[
 \mathcal P(I)=I\cap\Proj(D).
\]
The third row reads it off exactly. Two pairs $(I,J)$ and $(I',J')$ have identical profiles precisely when their respective sets $\mathcal P$ are equal. These are tests against the same particular elements of $D$, not just numbers of true tests.

Let $I_{\rm pr}$ be the closed two-sided ideal generated by $\mathcal P(I)$. Then $I_{\rm pr}\subseteq I$ and $\mathcal P(I_{\rm pr})=\mathcal P(I)$, so this is the least ideal having that profile. This standard ideal operation relates to the established ideal property \cite{PP}; its exact connection with forced orders is as follows.

\begin{theorem}[Exact profile blindness criterion]\label{thm:blind}
For fixed $D$ there exist two such quotient diagrams with identical all-$D$-projection profiles but differing forced order $p_I\le p'_J$ if and only if there are proper $I,J$ such that
\begin{equation}
 I+J=D,\qquad I_{\rm pr}+J_{\rm pr}\ne D .
 \label{eq:blind}
\end{equation}
More precisely a pair of profiles forces a positive answer in every matching quotient diagram exactly when the sum of the two least ideals is $D$.
\end{theorem}
\begin{proof}
For ideals obeying \eqref{eq:blind}, the order is forced by Theorem~\ref{thm:forced}. Replacing each by its projection-generated subideal preserves the profiles but changes their sum to a proper ideal, so the order ceases to be forced. Conversely if two diagrams have identical profiles but different forced orders, call the ideals of the forced pair $I,J$. Both pairs contain the same least ideals. The second pair has proper sum, so the least sum is proper; the first has sum $D$. For the final assertion a full least sum forces every matching pair to have full sum; a proper least sum is itself realized by the least-ideal diagram, where the order is not forced.
\end{proof}

A profile deciding the order positively in all matching quotient diagrams is not by definition a single original $D$-projection mediator; the latter has the distinct certificate in Theorem~\ref{thm:forced}. If all ideals of $D$ are projection-generated, \eqref{eq:blind} is impossible. This classifies the quotient-diagonal family, not arbitrary choices of noncentral vertex projections.

\subsection{Complete topological classification for matrix fields}
Let $X$ be a nonempty compact Hausdorff space and $D=C(X,M_d(\mathbb C))$ ($d\ge1$). If $X$ is metrizable this algebra is separable. Every proper closed ideal is of the form
\[
 I_K=\{f\in D:f|_K=0\},\qquad
 \varnothing\ne K\subseteq X\ \text{closed}.
\]
Indeed constant matrix units separate the entries of each ideal element, so every ideal is the matrix algebra over a single closed scalar ideal. Scalar ideals in $C(X)$ consist of functions vanishing on a closed set. For an ideal with common zero set $K$, let $u$ vanish on $K$. For any $\eta>0$, finitely many ideal elements $h_j$ have nonvanishing sets covering the compact set $\{|u|\ge\eta\}$ (if empty, approximate by zero). Then $g=\sum_j |h_j|^2$ in the ideal has a positive minimum on that set. The functions $ug/(g+\tau)$ lie in the ideal; for sufficiently small $\tau>0$ their uniform difference from $u$ is at most $\eta$ on that compact set and at most $\eta$ elsewhere. Closedness gives $u$ in the ideal. Restriction $D\to C(K,M_d)$ is onto by entrywise Tietze extension. Then $I_K+I_L=D$ exactly when $K\cap L=\varnothing$: disjointness permits a continuous scalar function zero on $K$ and one on $L$ and its complement; a shared point forces the sum to vanish at that point.

Define clopen saturation
\[
 \widehat K=\bigcap_{\substack{E\subseteq X\ {\rm clopen}\\K\subseteq E}}E.
\]
It consists of the points sharing the clopen-membership profile of some point in $K$. Indeed if $x$ shares the profile of no $k\in K$, for each $k$ a clopen set contains $k$ and excludes $x$ (take the complement when necessary). Finitely many cover compact $K$; their clopen union excludes $x$. Conversely a point sharing the profile of a $k\in K$ is in every clopen containing $K$.

\begin{theorem}[Clopen saturation classification]\label{thm:clopen}
For $D=C(X,M_d)$ one has $(I_K)_{\rm pr}=I_{\widehat K}$. Consequently:
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item All ordinary projection profiles identify exactly $\widehat K$ and $\widehat L$.
\item The order is forced exactly when $K\cap L=\varnothing$; it has a $D$-projection mediator exactly when $\widehat K\cap\widehat L=\varnothing$.
\item Two quotient diagrams over $D$ with identical full profiles but different forced order exist if and only if $X$ fails to be zero-dimensional (to have a clopen base).
\end{enumerate}
\end{theorem}
\begin{proof}
The rank of a continuous projection field is a continuous integer-valued function (its matrix trace). Its zero set is clopen. Every projection in $I_K$ therefore vanishes on $\widehat K$, giving $(I_K)_{\rm pr}\subseteq I_{\widehat K}$. Conversely if $f$ vanishes on $\widehat K$, consider for $\eta>0$ the compact set $\{\|f(x)\|\ge\eta\}$, which is disjoint from $\widehat K$. Each point belongs to a clopen set disjoint from $K$. A finite union covers this compact set and is still disjoint from $K$. Its characteristic function times the constant identity matrix is a projection $e\in I_K$, and $\|f-ef\|\le\eta$. Thus $f$ belongs to the closed ideal generated by the projections of $I_K$. This proves the formula and (a).

The forced-order assertion in (b) follows from Theorem~\ref{thm:forced}. If a projection $h\in D$ is identity on $K$ and zero on $L$, its full-rank set is clopen separating $K,L$, and therefore also their saturations. Conversely if the compact saturations are disjoint, each pair of their points has different clopen profiles. At each point of the first saturation finitely many clopen neighborhoods can be intersected so that their intersection excludes the whole second saturation, by compactness. Finitely many of the resulting clopens cover the first saturation. Their union separates the two, and its characteristic function times the identity is a mediator.

If clopens separate points of $X$, for each point and open neighborhood its compact complement can be excluded by finitely many clopens containing that point. Their intersection is a clopen neighborhood inside the given one. Thus clopen separation is equivalent here to having a clopen base. In this case all saturations equal their original closed sets, so profiles determine forced order by (a),(b). If some distinct $x,y$ are not clopen separated, compare $K=\{x\},L=\{y\}$ with $K'=\{x\},L'=\{x\}$. The two pairs have identical saturations and disjoint versus intersecting sets, respectively. This proves (c). No connected-component openness assumption is needed.
\end{proof}

In particular if $X=[0,1]$, every nonempty closed subset has saturation $X$, and all proper ideals have the same projection profile $\{0\}$. Choose $K=\{0\},L=\{1\}$ versus $K=\{0\},L'=\{0\}$. Both have vertex algebras abstractly equal to $D\oplus M_d$ at both vertices, with the same every-$D$-projection profile by \eqref{eq:tests}. In the first, the central spectral projection $e=\mathbf1_{\{0\}}(g)$ of $g(t)=t1_d$ in $D^{**}$ satisfies $q_{I_K}^{**}(e)=1$ and $q_{I_L}^{**}(e)=0$, so the order is forced. In the second, joint evaluation at $0$ on the quotient summands witnesses failure, and no bidual mediator exists. Theorem~\ref{thm:forced} supplies a faithful model even with that failing summand. For $d=1$ both entire vertex projection sets are four-element Boolean algebras and the boundary projection set is $\{0,1\}$. All comparisons and Boolean operations on the entire vertex projection sets agree in the two diagrams, as do the literal boundary projection identifications. The $d=2$ case also has finitely many projection generators for the boundary.

\subsection{Arbitrary hidden forced orders on the same finite tree}
\begin{theorem}[Uniform boundary and arbitrary graphs]\label{thm:graphs}
Fix any finite tree $T$ with $m\ge2$ vertices, and any finite simple graph $G$ on the same vertex set. There are concrete faithful vertex diagrams over the fixed separable boundary
\[
 D=C([0,1],M_2(\mathbb C))
\]
on every edge of $T$, with abstract vertex algebra isomorphism type $D\oplus M_2^m$, satisfying:
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item Each boundary is generated by the same three marked projections. Each vertex is generated by their boundary images and one private binary projection $p_i$.
\item All comparisons with every $D$-projection in both directions, for both signs of every private label, are independent of $G$. The marked local diagrams reflect order, and all boundary projection comparisons are fixed.
\item For distinct vertices $i,j$, the only possibly forced comparison of private signs is $p_i\le p'_j$ or its complementary reverse $p_j\le p'_i$. It is forced precisely when $\{i,j\}$ is not an edge of $G$.
\item All these positive forced orders are certified by central support projections in the biduals along their tree paths, but no ordinary boundary-projection chain witnesses them.
\end{enumerate}
\end{theorem}
\begin{proof}
Choose one distinct point of $(0,1)$ for each edge of $G$. Assign it to the two incident vertices. Augment the set at vertex $i$ by $m-\deg_G(i)$ new points private to $i$ and distinct from all points chosen elsewhere. Thus there are nonempty finite closed sets $K_i$ with exactly $m$ points each, and
\[
 K_i\cap K_j\ne\varnothing\quad\Longleftrightarrow\quad\{i,j\}\in E(G)
 \quad(i\ne j).
\]
Put $I_i=I_{K_i}$ and $A_i=D\oplus D/I_i$, using the same diagonal map $j_i(d)=(d,q_{I_i}(d))$ on every edge incident to vertex $i$. Connectedness of $T$ implies that all $D$-representations coincide in every joint model. Because restriction onto any finite matrix tuple is surjective by scalar continuous interpolation of each entry, $D/I_i\simeq M_2^m$. Thus all abstract vertex algebras are fixed, though their maps from $D$ depend on the sets.

For finite boundary labels, take the three generating projections from \cite[Section 18.3]{hig8}:
\[
 a=\begin{pmatrix}1&0\\0&0\end{pmatrix},\quad
 b=\tfrac12\begin{pmatrix}1&1\\1&1\end{pmatrix},\quad
 c(t)=\begin{pmatrix}
 f(t)&\sqrt{f(t)(1-f(t))}\\
 \sqrt{f(t)(1-f(t))}&1-f(t)
 \end{pmatrix},\qquad f(t)=\tfrac{1+t}{4}.
\]
The constant matrix units are generated by $a,b$ since $ab(1-a)=e_{12}/2$. Compressing $c$ by $a$ gives $f e_{11}$; matrix units give $f1_2$. The affine function $f$ of nonzero slope generates scalar continuous functions by functional calculus, so these three projections generate $D$. At $t=0$ their six ray labels including complements are distinct: respectively the coordinate axes, slopes $1,-1$, and slopes $\sqrt3,-1/\sqrt3$. Thus six proper labels are incomparable there and hence incomparable as fields. Their diagonal boundary images generate $j_i(D)$ in $A_i$. Multiplying those images by $p_i=(0,1)$ or $p'_i=(1,0)$ recovers both complete summands. Every private sign is incomparable with every nonzero proper projection of $D$ because each proper nonzero projection field has constant rank one on the interval, and its restriction to nonempty $K_i$ is neither zero nor full. Formula \eqref{eq:tests} verifies all four comparisons including the bounds. This gives (i),(ii); each finite local source is the horizontal sum of its four binary blocks, with only the bounds identified, so all local complements and orthogonal sums are preserved.

For a faithful common model choose faithful unital representations $\rho_D$ of $D$ on $H_D$ and $\rho_\ell$ of $D/I_\ell$ on $H_\ell$. On $H_D\oplus\bigoplus_{\ell=1}^m H_\ell$ let $\pi_i(d,a)$ act by $\rho_D(d)$ on $H_D$, by $\rho_i(a)$ on $H_i$, and by $\rho_\ell(q_{I_\ell}(d))$ on $H_\ell$ for $\ell\ne i$. Faithfulness follows from the $H_D,H_i$ components, and the represented $D$ agrees on all components. Here $p_i$ projects onto $H_i$ exclusively; all components are nonzero. Therefore for $i\ne j$ the following table gives the whole forced-order comparison:
\[
\begin{array}{c|cc}
 &p_j&p'_j\\ \hline
 p_i&\text{not forced}&I_i+I_j=D\\
 p'_i&\text{not forced}&\text{not forced}
\end{array}
\]
The three negative entries follow already in the faithful common model (the lower left fails on $H_D$; the lower right fails on $H_j$). If $I_i+I_j=D$, the remaining order follows in every common model by Theorem~\ref{thm:forced}. Its central mediator $z_{I_i}$ can be used on every edge of the unique path $i\leadsto j$, since both incident edge maps at any intermediate vertex have identical normal extensions $j_\ell^{**}$, so the intermediate comparisons are equalities.

If $I_i+I_j\ne D$, represent $D/(I_i+I_j)$ unitally on a nonzero Hilbert space. At $i,j$ use their second summands followed by the quotient onto this common representation. At every other vertex use the first $D$ summand followed by the same quotient representation. All edge representations coincide. In this summand $p_i=p_j=1$, so $p_i\not\le p'_j$; adding it to the faithful base yields a faithful common model with that nonorder. By the previous ideal-sum computation this happens exactly when $K_i\cap K_j\ne\varnothing$, giving (iii).

Every ordinary boundary projection starting a mediating chain would have to dominate $p_i$ and hence be $1$ by rank constancy and \eqref{eq:tests}. All subsequent mediators would also have to be $1$ since the intermediate embeddings are the same injective maps and the comparisons go upwards. But $j_j(1)\not\le p'_j$ because $p_j$ is nonzero. This proves (iv).
\end{proof}

Take $T$ of one edge and $G$ empty versus $G$ comprising its single possible edge. Their forced orders differ with identical profiles; even the abstract vertex algebras agree. The earlier singleton example has smaller quotient summands. Path length zero involves only one vertex; by faithfulness any order within it is its intrinsic order, with no boundary mediation. When the same local marked comparisons are preserved this order cannot differ. Hence the minimum length for this boundary-mediated separation is one. The graph theorem gives arbitrary families of these invisible differences on any fixed finite tree rather than a single exceptional edge. On each path the tests of every possible original edge projection sequence are identical across the two models: endpoint comparisons are in \eqref{eq:tests} and intermediate comparisons are comparisons of the same two elements of $D$ via a faithful map. In the faithful base models all private signs are distinct from each other and from the proper boundary labels, by the exclusive summands and the faithful $D$ summand. Thus the common horizontal-sum source has a faithful weak realization even when a cross nonorder fails to be reflected.

\section{Finite trajectories versus exact lattice relations}\label{sec:gaps}
The finite-tree norming theorem fixes trajectories of finitely many words. Does this mechanism also produce finite witnesses of exact meet and join data if one specifies a uniform separation from the nonclosed-sum boundary? Two independent questions arise. One is preserving a finite list of polynomial expectations; the other is satisfying the entire operator identities at once.

\subsection{A gap localizer for exact meets}
Let $P,Q,M$ be orthogonal projections, and $0\le\gamma<1$. The following condition is exact:
\[
 PM=QM=M,\qquad \gamma^2(P-M)-(PQP-M)\ge0 .
\]
It is equivalent to $M=P_{\mathrm{ran}P\cap\mathrm{ran}Q}$ with Friedrichs cosine between the two ranges at most $\gamma$. Indeed $M$ is already a lower bound, and a unit vector in the common range perpendicular to it would give a negative quadratic form $\gamma^2-1$. Conversely for the actual meet,
\[
 PQP-M=(P-M)(Q-M)(P-M)
\]
is positive on the range of $P-M$, with norm equal to the square of the Friedrichs cosine. Thus the remaining inequality is exactly the claimed angular bound. Replacing $P,Q,M$ by the respective complements gives the join version, using equality of the Friedrichs cosines for a pair of subspaces and their respective orthogonal complements. This follows from Halmos's two-projection decomposition described above: the generic block has squared cosine $\|C^2\|$ for both pairs and the signed intersections contribute zero.

If a finite lattice diagram is named by projections for all intermediate nodes, linear and quadratic equations for complements and orthosums and the above degree-three inequality for each specified meet or dual join encode precisely the gap-constrained projection diagram. The inequality is operator positivity, not just the nonnegative expectation of a single polynomial.
\subsection{All-order compactness for fixed exact diagrams}

For clarity, fix any finite diagram with corresponding finite alphabet of selfadjoint noncommuting variables $x_1,\ldots,x_N$ as in the previous section. Include their projection relations $x_i^2=x_i$, all finite specified relations $\mathcal E$ (with adjoints), Hermitian polynomial localizers in a finite list $\mathcal G$ as in the preceding localizer inequality, and separation constraints for precisely the desired unequal labels. We present the complex form; the real form uses real coefficients and real Hilbert spaces. The later concrete counterexample data are real.

A truncated moment at order $d$ is a complex-linear Hermitian functional $L_d$ on words of degree at most $2d$ with:
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item $L_d(1)=1$ and $L_d(f^*f)\ge0$ if $\deg f\le d$;
\item $L_d(u e v)=0$ for every equality polynomial $e$ (including projection relations and adjoints) and words $u,v$ with total formal degree at most $2d$;
\item $L_d(f^*g f)\ge0$ for every $g\in\mathcal G$ and polynomial $f$ with $2\deg f+\deg g\le2d$;
\item $L_d((x_a-x_b)^2)\ge\delta$ for every designated unequal pair $(a,b)$, for $d\ge1$.
\end{enumerate}
Constants and complemented labels can either be identified with their polynomial expressions or be represented by extra projection variables with the corresponding equations. These are precisely the ordinary moment-matrix, equality, and localizing-matrix constraints; no finite-dimensional representability or flat-rank hypothesis is imposed.

\begin{theorem}[Exact fixed-source reconstruction]\label{thm:gns}
For any finite diagram, fixed $\gamma<1$ and fixed $\delta>0$, the following are equivalent:
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item At every sufficiently large order $d$ the above moment constraints admit a solution, with the same $\delta$ and the same finite relations and localizers. Solutions across orders need not be consistent.
\item There is a real (in the real version) or complex Hilbert-space realization by genuine orthogonal projections of all the original finite relations and exact prescribed meets and joins with the required angle bounds, and a state represented by a unit vector separating all designated pairs by the squared-difference expectation at least $\delta$.
\end{enumerate}
No finite-dimensional conclusion is included in (b).
\end{theorem}
\begin{proof}
From (b), evaluate all words on the model and take expectations in the specified vector. The operator inequalities make all the allowed localizing expectations positive; the relation word multiples vanish. This gives (a).

Conversely choose moments at orders tending to infinity. We first obtain a bound independent of the truncation order. If a word $w=x_i v$ has length at most $d$, the projection relation and its word multiples imply
\[
 L_d(w^*w)=L_d(v^*x_i v)
 \le L_d(v^*v),
\]
because modulo the equation $x_i^2=x_i$,
$L_d(v^*(1-x_i)v)=L_d(((1-x_i)v)^*((1-x_i)v))\ge0$.
All words and relations used have degree at most $2d$. By induction and normalization $0\le L_d(w^*w)\le1$. Positivity gives Cauchy--Schwarz on the word span of degrees at most $d$; any word $z$ of length at most $2d$ splits as $u^*v$ with both lengths at most $d$, so $|L_d(z)|\le1$. Because the alphabet is finite, its words are countable; compactness of the closed unit disk (or interval) and a diagonal subsequence yield convergent values on every word as $d\to\infty$. Their limits define a normalized Hermitian linear functional $L$ on the full free unital algebra. All fixed finite-degree conditions survive: positivity of squares, equality word multiples, positivity of every localizing form, and the designated expectation gaps. No cross-order coherence was assumed.

For the GNS construction let $\mathcal N=\{f:L(f^*f)=0\}$ and give the quotient the inner product induced by $L(f^*g)$ (conjugate-linear in the first slot). Cauchy--Schwarz makes it well-defined. For each generator,
\[
 \|[x_i f]\|^2=L(f^*x_i^2 f)=L(f^*x_i f)\le L(f^*f)=\|[f]\|^2 .
\]
The same projection identity for $1-x_i$ proves the inequality. Thus left multiplication preserves the null subspace, descends, and extends to a bounded contraction on the Hilbert completion. It is selfadjoint by the inner product, and its square equals itself by the relation. More generally, for any equality polynomial $e$ and $f$ we have $\|[ef]\|^2=L(f^*e^* e f)=0$: expanding the surrounding polynomials gives equality word multiples. Hence the evaluated relation vanishes on a dense set, and by boundedness it vanishes everywhere. Each localizer $g$ is a bounded selfadjoint operator satisfying
$\langle [f],g(X)[f]\rangle=L(f^*g f)\ge0$ on the dense set, so it is positive on the completion. The cyclic vector $[1]$ has norm one and the designated differences have the claimed expectations by the limiting constraints. The preceding localizer equivalence and the induction on all subterms identify every designated meet and join exactly, with the angle bound, proving (b).
\end{proof}
This is the projection-specific version of the established noncommutative moment compactness mechanism. The new precision needed here is the exact angle-and-meet localizer, which prevents limits from silently altering the prescribed joins or intersections.

\subsection{An obstruction in a fixed uniformly separated diagram}
The following result, from the unpublished supporting proof record \cite{frt021}, shows that the finite-tree norming argument cannot be transplanted into unrestricted strong-lattice realization. Use variables $p,r,s,w$ with $q=p^\perp$ and require
\[
\begin{gathered}
 w\le q,\ w\ne q,\qquad
 r\wedge p=r\wedge q=0,\quad r\vee p=r\vee q=1,\\
 s\wedge p=s\wedge q=0,\quad
 s\vee q=1,\quad s\vee p=p\vee w.
\end{gathered}
\]
A finite-dimensional realization would imply
$\dim p=\dim q=\dim s=\dim w$ by the dimension formula: the two sums with $r$ show equality of the axis dimensions, the sum $s\vee q$ gives $\dim s=\dim p$, and the last equality forces $\dim w=\dim s$. Hence no finite-dimensional model of the displayed diagram exists, even without angle constraints.

Nevertheless a realization exists on $K\oplus K$, where $K=\ell^2(\mathbb N)$, with the two coordinate axes $p,q$, unilateral shift $U$, $r=\operatorname{graph}(1)$, $s=\operatorname{graph}(2U)$ and $w=0\oplus UK$. All listed sums are algebraically closed; the second coordinate images of $r,s$ are respectively $K,UK$, so the relations follow directly. Also $q-w$ is the projection onto the missing shift coordinate and has norm one. In this witness every actual named child pair has Friedrichs cosine at most $3/\sqrt{10}<1$, indeed the supporting proof checks all signed pairs among the fourteen listed labels (including complements and the missing-axis projection). For the graph pair the two isometric parametrizations $x\mapsto(x,x)/\sqrt2$ and $x\mapsto(x,2Ux)/\sqrt5$ yield cross operator $(1+2U)/\sqrt{10}$, of norm at most $3/\sqrt{10}$. Axis comparisons follow from the two coordinate norms; comparisons with complements of graphs use the reduced two-projection decomposition and the lower bound $\|(1+2U)x\|\ge\|x\|$. The supporting report gives the full comparison, including the kernel of the adjoint of $1+2U$. The finite obstruction itself is the familiar finite-dimensional dimension formula; the substantive boundary is that this obstruction survives simultaneously with the explicit uniform angle bound and degree-three localizing constraints.

For any fixed order $d$, one can match all scalar moments of degree at most $2d$ from this infinite witness by finite-dimensional projections, by taking $F$ to be the span of the chosen state vector $\xi$ and all vectors $w(P)\xi$ for words of length at most $d$. For each generator $P_i$, include the input and output vectors arising from words of length at most $d-1$; their corresponding $P_i$ and $1-P_i$ components lie in orthogonal subspaces of $F$. Define a projection on $F$ onto the span of the former components (assign the unused orthogonal complement to the zero side). The result acts correctly on all tracked input vectors. Every expectation of a word of length at most $2d$ is an inner product of two word vectors of length at most $d$, hence agrees exactly. However the finite tuple cannot satisfy the entire displayed lattice diagram. This cleanly separates exact moment matching from satisfaction of operator equalities on an entire finite carrier.

The comparison with the angle-preserving finite-witness obstruction in the companion Hilbert-lattice survey \cite{hilsurvey} is instructive. That theorem allows a failed pure equation and shows that even relaxing its uniform angle bound need not admit a finite counterevaluation under the bound. The present example is different: it specifies a finite relation diagram, and its exact finite realization is impossible regardless of the angles. A quantitative theorem for the finite-tree C*-presentation class would therefore require structural input beyond local angle bounds.

\section{States: positive functionals and representation data}
\label{sec:state}
A state on an abstract unital C*-algebra $A$ is a linear functional $\phi:A\to\C$ with $\phi(a^*a)\ge0$ and $\phi(1)=1$. The space of states is compact convex in the weak-* topology. Indeed it is the intersection of the weak-* closed normalization and positivity conditions with the weak-* compact unit ball of $A^*$; positivity and normalization imply norm one. On $M_d(\C)$, writing $\phi(e_{ij})=\rho_{ji}$ gives a unique density matrix $\rho=\rho^*\ge0$, $\operatorname{Tr}(\rho)=1$, and $\phi(a)=\operatorname{Tr}(\rho a)$. Positivity of $\rho$ follows by testing on rank-one positive matrices. A finite direct sum of full matrix blocks admits one normalized density matrix per active block and nonnegative weights summing to one.

Two frequently conflated refinements must be separated. Faithfulness requires $\phi(a^*a)>0$ whenever $a\ne0$. Traciality requires $\phi(ab)=\phi(ba)$ for all $a,b$. The first is separation, the second is a symmetry condition. On a full matrix algebra the trace condition forces the unique normalized matrix trace, by evaluating on matrix units; faithfulness alone does not. On a von Neumann algebra a third condition is normality, i.e. preservation of suprema of bounded increasing nets of positive elements. It is additional analytic data, not a predicate on the algebraic multiplication alone. The GNS construction in Section 3.1 converts any state into a vector state of a representation, but a single GNS representation need not be faithful for an arbitrary state, and a vector state need not be faithful even if its representation is. A faithful state certainly gives a faithful GNS representation: if $\pi_\phi(a)=0$, then $\phi(a^*a)=0$.

For finite-dimensional unital inclusions, trace extension has an exact linear description (Section 3.4). For arbitrary states the analogous feasibility task is a positive-functional extension problem. Compatible restrictions are necessary; requiring a global state on a fixed universal amalgam adds positivity on mixed words. The full amalgamation embedding results of Armstrong--Dykema--Exel--Li \cite[Theorem 4.2]{adel} solve the trace-compatible finite-dimensional edge problem at the representation level, but are not a classification of all global states with given marginals. A central common theme is therefore the distinction between the existence of a state, faithfulness of the induced event model, and a finite-dimensional separating family.

\section{Probability: events, joint distributions and the moment problem}
\label{sec:probability}
For a projection $p$ the scalar $\phi(p)$ lies in $[0,1]$. For orthogonal $p_i$ with sum $1$, the sequence $\phi(p_i)$ is a probability distribution by linearity. For a positive operator-valued measurement (POVM) $e_i\ge0$, $\sum_i e_i=1$, the same normalization holds. This common rule does not identify effects with projections: an effect may satisfy $e_i^2\ne e_i$, and the two classes support different algebraic relations.

If $p$ and $q$ commute, $pq,p(1-q),(1-p)q,(1-p)(1-q)$ are an orthogonal PVM and define a joint classical distribution. The product $pq$ need not be self-adjoint in the noncommuting case; treating $\phi(pq)$ as a probability is therefore invalid. For example let $p$ be projection onto $(1,0)$ in $\C^2$, $q$ projection onto $(1,1)/\sqrt2$, and let $\phi$ be the vector state of $(1,i)/\sqrt2$. Then
\[
 \phi(pq)=\frac{1+i}{4},\qquad \phi(pqp)=\frac14.
\]
The distinction is physically meaningful: the latter positive quantity is the joint probability of an ideal sequential test with outcome $p$ followed by outcome $q$, while the first is a complex moment.

Even for real positive values of all individual projection probabilities, existence of a common quantum model is not automatic. Ac\'in--Fritz--Leverrier--Sainz \cite[Theorem 6.2.2]{r31} characterize the relevant contextual probability class using all-order moment positivity. The localizer approach of Pironio--Navascu\'es--Ac\'in \cite[Theorem 1]{r36} extends this mechanism to Archimedean polynomial optimization. Sections 6 and 15 distinguish all-order existence, finite truncation and finite exact lattice realization. In particular, the fixed-gap example in Section 15.3 excludes a naive inference from an arbitrary finite collection of scalar moment equalities to the exact intended lattice configuration. This is why probabilistic representability and an embedding of the event order are treated as separate questions.

\section{Measurement: effects, instruments and dilation}
A measurement with finite outcome set $I$ is specified at the level of outcome probabilities by effects $(e_i)_{i\in I}$ with $\sum_ie_i=1$. It is sharp if the effects are projections. At the level of post-measurement states an instrument on $A$ instead consists of completely positive maps $\Phi_i:A\to A$ such that $\sum_i\Phi_i(1)=1$; the probability of $i$ in a state $\phi$ is $\phi(\Phi_i(1))$. When this number is nonzero, the conditional output state is the functional
\[
 a\longmapsto\frac{\phi(\Phi_i(a))}{\phi(\Phi_i(1))}.
\]
Complete positivity ensures that ancillary matrix extensions remain positive, and normalization follows by substitution of $1$. The same effect can belong to different instruments. For a unitary $u_i$, the maps $a\mapsto e_i^{1/2}a e_i^{1/2}$ and $a\mapsto e_i^{1/2}u_i^*a u_i e_i^{1/2}$ have identical effects, but generally different conditional states. Thus the operator-system structure of effects alone does not determine dynamics.

A useful finite-family dilation is explicit in a faithful representation of $A$ on $H$. Put $K=\bigoplus_{i\in I}H$, $V\xi=(e_i^{1/2}\xi)_i$, and let $P_i$ be the coordinate projectors. Since $V^*V=1$, $V$ is isometric and $V^*P_iV=e_i$. This proves an elementary one-measurement dilation without preserving products under compression. It gives no proof that every compatible family of finite local effects can simultaneously be dilated while respecting arbitrary overlap relations. The exact complete-order/dilation criterion in Anoussis--Chatzinikolaou--Todorov \cite[Theorem 4.3]{r52} addresses a specified universal hypergraph operator system, not arbitrary choices of instruments. The C*-amalgamation machinery below enforces common homomorphisms on boundary algebras, a stronger condition than equality of selected probability marginals.

For projections, the sequential Lüders effect $pqp$ is a positive contraction (as in Section 17). Its relationship to $p\wedge q$ is governed by spectral behavior near one, not merely by the two outcome probabilities. Section 15.1 supplies the corresponding gap localizer for exact meet equations. This provides a concrete way to retain intended events when replacing sharp measurements by algebraic optimization constraints.

\section{Composition: tensor, commuting and glued models}
A two-system tensor product requires a C*-norm on the algebraic tensor product $A\odot B$. The spatial norm is obtained from faithful Hilbert representations with independent tensor factors. The maximal norm is the supremum over all representations determined by commuting representations of the two factors on a common Hilbert space. They agree on the elementary inclusions and on each algebraic elementary tensor norm, but need not agree on sums of tensors. If $A$ is nuclear, the norms agree with any C*-partner $B$. Pisier \cite[Corollary 9.5]{r96} supplies examples showing why equality for a specified pair is not a substitute for this universal condition; see also Section 5.3.

For states $\phi_A$ and $\phi_B$ the product functional on elementary tensors is $\phi_A(a)\phi_B(b)$; tensoring GNS representations shows positivity for the minimal tensor product, hence also for the maximal one by the quotient map. More general states give entanglement. For finite local PVMs $p_{a|x}$ and $q_{b|y}$, the joint probabilities in a tensor state are
\[
 P(a,b|x,y)=\phi(p_{a|x}\otimes q_{b|y}).
\]
They satisfy the no-signalling marginals because $\sum_bq_{b|y}=1$ is independent of $y$. In the commuting-representation model the same calculation uses $p_{a|x}q_{b|y}$; positivity follows from commutation. It is not valid to deduce finite-dimensional tensor realizability from these marginal equations.

An amalgamated free product is a different operation: it identifies two representations of a common boundary algebra but does not impose commutation of the remaining generators. The comparison is summarized in Sections 4.2 and 9. The graph mechanism in Section 13 has independent separator conditions because common boundary identities must hold simultaneously. These cannot be recovered from checking tensor independence or no-signalling constraints. Caspers--Fima \cite[Theorem 2.26]{r91} provide a commuting-edge graph product construction in the specified reduced setting; it is not the same construction as arbitrary amalgamation over an edge algebra. This distinction must be retained whenever a composite physical system is modeled by a universal presentation.

\section{Quantum information: correlations, certificates and exactness}
There are at least three distinct questions about a game presentation: whether its universal operator algebra has a unital representation, whether it has a specified finite-dimensional realization with a required state, and whether its correlation vector can be approximated by finite-dimensional tensor models. These questions refer to different data and may have different answers. Synchronous game algebras provide a technically controlled interface between projections and tracial states (Section 8); finite-dimensional tracial models have direct-sum matrix block descriptions, whereas general traces may have infinite-dimensional GNS closures.

The synthesis of Lupini et al. \cite[Theorem 5.3]{r64}, Dykema--Paulsen's projective and tracial comparison \cite{dp}, and the perfect-strategy separation method of Bene Watts--Helton--Klep \cite[Theorem 4.3]{r70} gives a useful set of tests, not a single universal algorithm. The finite-dimensional strategy condition in the first source is distinct from tracial representation in arbitrary dimension; the polynomial/SOS alternative in the last source is a certification theorem for its specified Archimedean setting. Ji--Natarajan--Vidick--Wright--Yuen \cite{mip} show a profound obstruction to identifying the relevant commuting and finite-dimensional-closure models in general nonlocal games. None of these results, solely by replacing measurement symbols with lattice terms, establishes the decidability or undecidability of a fixed pure OML equation theory.

The finite representation bounds discussed in Sections 9 and 11 are therefore useful in quantum information only when the input belongs to their exact diagram class. The projection transport results in Sections 13--14 handle specific compatibility constraints across overlapping algebras; the gap analysis in Section 15 identifies a further distinction between finite correlations and intended event geometry. This hierarchy motivates the open questions in the next section: efficient finite witnesses, global models on cyclic graphs, and robust order-preserving approximation. Their resolution would sharpen the connection between operator-algebra classification and finite quantum information protocols without assuming a general Hilbert embedding theorem.

\section{Research agenda: a hierarchy of exact questions}
The preceding discussion closes some tempting research formulations. It also isolates a hierarchy of questions that are neither mere reformulations of the general undecidable hypergraph problem nor repetitions of known finite-tree criteria. The problems below concern the precise semantic data specified, rather than the broad question of deciding arbitrary quantum event relations.

\subsection{Finite scale and global transport on width-two graphs}
For fixed finite-dimensional matrices over algebraic coefficients, exact transport feasibility is a finite polynomial system on a product of unitary groups. The separator theorem gives a set-theoretic elimination order whose scope remains small, but no bound on the size or degree of an exact resulting semialgebraic description. One genuinely quantitative problem is to compare its computational complexity to direct quantifier elimination when vertex matrix size and the dimension of the edge algebra are bounded. A useful positive result would give an upper bound on the number of algebraic inequalities or connected components in the represented transfer sets, or a tractable representation of them for restricted commutant pairs. It would not follow just from counting separator variables, as their matrix sizes enter the real algebraic constraints.

A more difficult question varies the common integral scale $k$ of fixed vertex representation multiplicities. The theta example gives a fixed family with no joint realization at any $k$ despite local trace compatibility and separately feasible cycles. In particular the earlier unconditional proposal that a faithful joint Hilbert representation and compatible positive multiplicity ratios imply some faithful finite realization with those ratios is false: the underlying Boolean diagram does have a finite faithful representation at other ratios, and can be amplified to an infinite one. An unrestricted common-scale decision theorem must account for this example, not look for a larger dimension that could overcome the rank contradiction. The candidate is now the decision problem for the \emph{actual} existence of some integral scale in the fixed-ratio family when treewidth is at most two and interfaces are copies of $\C^2$. It is not enough to decide each fixed integer scale separately.

One route is to search for complete rank inequalities for the separator data generated by pairs of binary edge projections in a shared vertex. The example shows that shared hidden intersection ranks can support incompatible interval constraints. For a general vertex, one must determine which tuples of ranks are simultaneously attainable, including mixed products and joint kernel dimensions. A proposed finite set of rank inequalities must be shown sufficient by realizing each compatible separator tuple in a common matrix space and verifying all transport relations. A potential counterexample should exhibit equal rank profiles with differing exact transport feasibility and show that the mismatch persists through all common ampliations. In either direction the target is a decision procedure with mathematically defined input and output.

\subsection{Optimal finite-tree norming dimension}
Existence of a matrix norming bound for vertex polynomials has been proved under compatible faithful finite-dimensional trace hypotheses. There are two parameters in the bound: the least common matrix size $n$ determined by positive integer restriction multiplicities, and the word-trajectory length $L$. The bound $nL\max_v\dim A_v$ is not generally sharp; it counts all potential vertex spans and permits unnecessary extra multiplicity. An important problem is to estimate the minimum exact norming size for a family with bounded local dimension, tree degree and word length, and determine whether the linear dependence on $L$ can be improved uniformly for the corresponding standard coordinate models.

For the arithmetic part, solve homogeneous rational equations for all vertex multiplicity vectors under $m_{vj}\ge1$. The positive cone is rational polyhedral, so a rational solution can be found with bounded denominators through basic feasible solutions of a suitably bounded linear program; clearing denominators yields integer vectors. An explicit uniform upper bound in terms of the number and magnitude of nonzero matrix entries can be obtained by determinant estimates, but it may be far from the least integral point. Lower bounds must arise from concrete multiplicity constraints and a nonzero polynomial whose exact norm cannot be attained below a proposed size. An example with large minimum dimension would need a positive case of the trace criterion, not a no-representation example.

For the operator part, the proof tracks a linear space generated by all partial word evaluations. It does not require the same invariant subspace for all vertices, since that would force a finite model of the entire input representation. An improved bound might exploit the minimal dimension of the common pointed subrepresentation required at each edge, rather than $\dim A_v$ times the entire number of vectors. Prove an estimate that is invariant under choice of the norming representation and verify whether universal trace constraints force a lower bound beyond the cyclic trajectory rank. This is an explicit finite-dimensional optimization problem, not the unrestricted equalities of free OMLs.

\subsection{The exact reach of ideal profiles}
The quotient-diagonal construction proves that every ordinary boundary projection comparison may fail to determine forced cross orders. For $D=C(X,M_d)$ the precise property controlling this family is zero-dimensionality of $X$, not merely finite rank of a named projection. For general $D$ the condition is whether projection-generated subideals preserve comaximality. An important remaining question asks whether this property, possibly with the ideal property or real rank zero, is sufficient for internal projection mediation of \emph{arbitrary} noncentral endpoints in a shared boundary embedding. The theorem for quotient-diagonal endpoints does not answer it.

To formulate an exact first problem, let $j_i:D\to A_i$ be faithful embeddings, $P\in\mathcal P(A_1)$, $Q\in\mathcal P(A_2)$, and suppose $P\le j_1^{**}(e)$, $j_2^{**}(e)\le Q$ for some $e\in\mathcal P(D^{**})$. Under specified regularity of $D$ and of the two embedded images, determine whether there exists $h\in\mathcal P(D)$ with the same inequalities. A candidate assumption must distinguish mere norm density of finite-spectrum self-adjoints from exact containment of specified bidual supports. The one-edge interval example and the quotient classification supply negative tests; they do not by themselves exclude stronger regularity assumptions.

A likely tactic is to translate the two constraints into the order interval between support projections in $D^{**}$ and identify their relation to open or closed projections of $D$. Any proof must show that an interpolating internal projection can be found for these particular endpoint supports. A weaker vector approximation is a different problem: one could require specified seminorm errors on finitely many vectors, and then track the effect of the resulting perturbation on a nonorder norm gap through a path. A sequence of increasingly accurate local approximations is insufficient for exact interpolation at the limit unless the target class supplies compactness or a closedness criterion.

\subsection{Gap-sensitive approximation for exact weak cell data}
The fixed uniformly separated diagram above disproves unrestricted finite strong-witness transfer even after adding gap localizers. The meaningful retained task concerns classes with no prescribed nonorthogonal meet or join constraints, for example genuine orthogonal-sum diagrams over finite-tree contexts satisfying the positive integer multiplicity condition, together with additional inequality constraints that are stable under the finite trajectory construction. For each input specify which equalities are universal factor relations, which are literal edge identifications and which are tested only by vector states. A guarantee about a finite number of scalar expectation gaps can be obtained from trajectory compression under the existing tree theorem; any new global meet equality should be treated as an additional constraint, not claimed to survive by that proof.

A more ambitious restricted strong-embedding problem asks which finite metric projection relations have stable finite realization within a fixed trace-compatible tree class. The localizers are bounded polynomials, but their positivity in a limit may not be reflected by a finite tuple whose matrix entries only match finitely many moments. A valid theorem must either construct a finite tuple satisfying every specified positivity operator inequality or provide an exact certificate that this is impossible. One could seek a classification of the special case where each meet is inside a single finite-dimensional vertex algebra, then determine the first inter-vertex case that forces new rank restrictions. The result would identify the boundary of finite strong embedding, not bypass the fixed-shift obstruction by assuming it away without saying so.

\subsection{Trace profiles beyond ordinary RFD}
A final challenge concerns prescribed states of universal full tree algebras. Suppose every finite-dimensional vertex has compatible trace weights, and the desired global tracial functional has specified finitely many cross-word values. Is there a computable criterion for which such data are realized by finite matrix trace models, in the closure of those models, or only in a tracial ultraproduct? These three outcomes must be distinguished. Even a positive finite norming theorem does not solve this trace question, and convergence of all finite moment tests does not guarantee a fixed exact finite model. The nonclosedness theorems for synchronous correlations motivate the distinction. Conversely restricting to trace-compatible trees may remove some known obstructions. Any proposed equivalence should be tested against the compatible-traces theorem, the prescribed fixed-ratio theta example, and the nonclosedness phenomena in the correct language, with explicit hypotheses identifying which obstructions remain.

\subsection{The known boundary and the residual research problem}
\begin{center}\small
\begin{tabular}{p{.29\linewidth}p{.32\linewidth}p{.26\linewidth}}
\toprule
Established mechanism & Remaining question & Incorrect shortcut\\
\midrule
RFD of finite tree with compatible traces & minimal norming dimension and dimension growth with marked constraints & RFD implies one finite faithful representation\\
Finite-scale separator elimination & decide existence over all scales with simultaneous faithful data & all individual cycles imply global consistency\\
Exact ideal support formula & characterize internal projections witnessing all forced orders & every bidual support has an internal projection separator\\
All-order gap moment compactness & finite exact witness under stated global hypotheses & local spectral gaps or fixed truncated moments suffice\\
Game algebra decision barriers & restricted graph families with an effective algorithm & undecidability for every subclass\\
\bottomrule
\end{tabular}
\end{center}

\section{Conclusion}
Full C*-amalgamation, tracial approximation and orthomodular representation theory intersect in projection presentations but ask different questions. The exact finite-tree matrix norming argument, width-bounded transport procedures, and the ideal-profile classification delineate useful positive classes. The fixed-ratio theta obstruction and the gap-localized shift diagram delineate their negative boundaries. The former shows that local compatibility does not ensure coherent global finite scales; the latter shows that spectral separation and exact finite word moments do not ensure simultaneous finite lattice relations. None of these theorems determines arbitrary freely chosen weak or strong Hilbert representations, or resolves the remaining general question of Harding--Wang Problem~8. The research questions that remain are now explicitly quantitative, structural or algorithmic rather than requests to reprove the known existence results.

\end{document}